\PassOptionsToPackage{unicode}{hyperref}
\PassOptionsToPackage{hyphens}{url}
\documentclass[
]{article}
\usepackage{amsmath,amssymb}
\usepackage{iftex}
\usepackage{listings}

\ifPDFTeX
  \usepackage[T1]{fontenc}
  \usepackage[utf8]{inputenc}
  \usepackage{textcomp} 
\else 
  \usepackage{unicode-math} 
  \defaultfontfeatures{Scale=MatchLowercase}
  \defaultfontfeatures[\rmfamily]{Ligatures=TeX,Scale=1}
\fi
\usepackage{lmodern}

\usepackage{newunicodechar}
\newunicodechar{⟦}{\ensuremath{[\![}}
\newunicodechar{⟧}{\ensuremath{]\!]}}
\newunicodechar{§}{\S}
\newunicodechar{Ü}{\"U}
\newunicodechar{é}{\'e}
\newunicodechar{ü}{\"u}
\newunicodechar{ő}{\H{o}}
\newunicodechar{—}{\textemdash}

\newunicodechar{¹}{\ensuremath{^{1}}}
\newunicodechar{²}{\ensuremath{^{2}}}
\newunicodechar{³}{\ensuremath{^{3}}}
\newunicodechar{⁰}{\ensuremath{^{0}}}
\newunicodechar{⁻}{\ensuremath{^{-}}}
\newunicodechar{ⁿ}{\ensuremath{^{n}}}
\newunicodechar{₀}{\ensuremath{_{0}}}
\newunicodechar{₁}{\ensuremath{_{1}}}
\newunicodechar{₂}{\ensuremath{_{2}}}
\newunicodechar{₃}{\ensuremath{_{3}}}
\newunicodechar{¬}{\ensuremath{\neg}}
\newunicodechar{±}{\ensuremath{\pm}}
\newunicodechar{·}{\ensuremath{\cdot}}
\newunicodechar{×}{\ensuremath{\times}}
\newunicodechar{∖}{\ensuremath{\setminus}}
\newunicodechar{∘}{\ensuremath{\circ}}
\newunicodechar{√}{\ensuremath{\sqrt{\ }}}
\newunicodechar{∞}{\ensuremath{\infty}}
\newunicodechar{∏}{\ensuremath{\prod}}
\newunicodechar{∑}{\ensuremath{\sum}}
\newunicodechar{′}{\ensuremath{\prime}}
\newunicodechar{″}{\ensuremath{\prime\prime}}
\newunicodechar{‾}{\ensuremath{\overline{\ }}}

\newunicodechar{ℕ}{\ensuremath{\mathbb{N}}}
\newunicodechar{ℤ}{\ensuremath{\mathbb{Z}}}
\newunicodechar{ℚ}{\ensuremath{\mathbb{Q}}}
\newunicodechar{ℝ}{\ensuremath{\mathbb{R}}}
\newunicodechar{ℂ}{\ensuremath{\mathbb{C}}}
\newunicodechar{ℓ}{\ensuremath{\ell}}

\newunicodechar{α}{\ensuremath{\alpha}}
\newunicodechar{β}{\ensuremath{\beta}}
\newunicodechar{γ}{\ensuremath{\gamma}}
\newunicodechar{δ}{\ensuremath{\delta}}
\newunicodechar{ε}{\ensuremath{\varepsilon}}
\newunicodechar{ζ}{\ensuremath{\zeta}}
\newunicodechar{η}{\ensuremath{\eta}}
\newunicodechar{θ}{\ensuremath{\theta}}
\newunicodechar{ι}{\ensuremath{\iota}}
\newunicodechar{κ}{\ensuremath{\kappa}}
\newunicodechar{λ}{\ensuremath{\lambda}}
\newunicodechar{μ}{\ensuremath{\mu}}
\newunicodechar{ν}{\ensuremath{\nu}}
\newunicodechar{ξ}{\ensuremath{\xi}}
\newunicodechar{π}{\ensuremath{\pi}}
\newunicodechar{ρ}{\ensuremath{\rho}}
\newunicodechar{σ}{\ensuremath{\sigma}}
\newunicodechar{τ}{\ensuremath{\tau}}
\newunicodechar{φ}{\ensuremath{\varphi}}
\newunicodechar{χ}{\ensuremath{\chi}}
\newunicodechar{ψ}{\ensuremath{\psi}}
\newunicodechar{ω}{\ensuremath{\omega}}
\newunicodechar{ϑ}{\ensuremath{\vartheta}}
\newunicodechar{ϕ}{\ensuremath{\phi}}
\newunicodechar{ϵ}{\ensuremath{\epsilon}}

\newunicodechar{Γ}{\ensuremath{\Gamma}}
\newunicodechar{Δ}{\ensuremath{\Delta}}
\newunicodechar{Π}{\ensuremath{\Pi}}
\newunicodechar{Σ}{\ensuremath{\Sigma}}
\newunicodechar{Φ}{\ensuremath{\Phi}}
\newunicodechar{Ψ}{\ensuremath{\Psi}}
\newunicodechar{Ω}{\ensuremath{\Omega}}

\newunicodechar{∧}{\ensuremath{\wedge}}
\newunicodechar{∨}{\ensuremath{\vee}}
\newunicodechar{∀}{\ensuremath{\forall}}
\newunicodechar{∃}{\ensuremath{\exists}}
\newunicodechar{⊢}{\ensuremath{\vdash}}
\newunicodechar{⊤}{\ensuremath{\top}}
\newunicodechar{⊥}{\ensuremath{\bot}}
\newunicodechar{≡}{\ensuremath{\equiv}}
\newunicodechar{≠}{\ensuremath{\ne}}
\newunicodechar{≤}{\ensuremath{\le}}
\newunicodechar{≥}{\ensuremath{\ge}}
\newunicodechar{≈}{\ensuremath{\approx}}
\newunicodechar{≃}{\ensuremath{\simeq}}
\newunicodechar{≅}{\ensuremath{\cong}}
\newunicodechar{≪}{\ensuremath{\ll}}
\newunicodechar{≫}{\ensuremath{\gg}}
\newunicodechar{∣}{\ensuremath{\mid}}
\newunicodechar{∤}{\ensuremath{\nmid}}

\newunicodechar{∈}{\ensuremath{\in}}
\newunicodechar{∉}{\ensuremath{\notin}}
\newunicodechar{∅}{\ensuremath{\varnothing}}
\newunicodechar{⊂}{\ensuremath{\subset}}
\newunicodechar{⊆}{\ensuremath{\subseteq}}
\newunicodechar{⊇}{\ensuremath{\supseteq}}
\newunicodechar{∩}{\ensuremath{\cap}}
\newunicodechar{∪}{\ensuremath{\cup}}
\newunicodechar{⊓}{\ensuremath{\sqcap}}
\newunicodechar{⊔}{\ensuremath{\sqcup}}
\newunicodechar{⊕}{\ensuremath{\oplus}}
\newunicodechar{⊗}{\ensuremath{\otimes}}

\newunicodechar{←}{\ensuremath{\leftarrow}}
\newunicodechar{→}{\ensuremath{\to}}
\newunicodechar{↔}{\ensuremath{\leftrightarrow}}
\newunicodechar{⟸}{\ensuremath{\Longleftarrow}}
\newunicodechar{⟹}{\ensuremath{\Longrightarrow}}
\newunicodechar{⟺}{\ensuremath{\Longleftrightarrow}}

\newunicodechar{⟨}{\ensuremath{\langle}}
\newunicodechar{⟩}{\ensuremath{\rangle}}
\newunicodechar{⟦}{\ensuremath{\llbracket}}
\newunicodechar{⟧}{\ensuremath{\rrbracket}}
\newunicodechar{⌈}{\ensuremath{\lceil}}
\newunicodechar{⌉}{\ensuremath{\rceil}}
\newunicodechar{⌊}{\ensuremath{\lfloor}}
\newunicodechar{⌋}{\ensuremath{\rfloor}}
\newunicodechar{⋮}{\ensuremath{\vdots}}
\newunicodechar{⋯}{\ensuremath{\cdots}}
\newunicodechar{⋱}{\ensuremath{\ddots}}

\newunicodechar{∎}{\ensuremath{\blacksquare}}
\newunicodechar{□}{\ensuremath{\square}}
\newunicodechar{▪}{\ensuremath{\blacksquare}}
\newunicodechar{△}{\ensuremath{\triangle}}
\newunicodechar{★}{\ensuremath{\star}}
\newunicodechar{☆}{\ensuremath{\star}}
\newunicodechar{⋆}{\ensuremath{\star}}
\newunicodechar{✓}{\ensuremath{\checkmark}}
\newunicodechar{✔}{\ensuremath{\checkmark}}
\newunicodechar{✕}{\ensuremath{\times}}
\newunicodechar{✗}{\ensuremath{\times}}
\newunicodechar{✘}{\ensuremath{\times}}

\ifPDFTeX\else
\fi
\IfFileExists{upquote.sty}{\usepackage{upquote}}{}
\IfFileExists{microtype.sty}{
  \usepackage[]{microtype}
  \UseMicrotypeSet[protrusion]{basicmath} 
}{}
\makeatletter
\@ifundefined{KOMAClassName}{
  \IfFileExists{parskip.sty}{%
    \usepackage{parskip}
  }{
    \setlength{\parindent}{0pt}
    \setlength{\parskip}{6pt plus 2pt minus 1pt}}
}{
  \KOMAoptions{parskip=half}}
\makeatother
\usepackage{xcolor}
\usepackage[paper=a4paper,top=2.5cm,bottom=2.5cm,left=2.5cm,right=2.5cm]{geometry}
\usepackage{color}
\usepackage{fancyvrb}

\DefineVerbatimEnvironment{Highlighting}{Verbatim}{commandchars=\\\{\}}
\newenvironment{Shaded}{}{}

\newcommand{\BuiltInTok}[1]{\textcolor[rgb]{0.00,0.50,0.00}{#1}}

\newcommand{\CommentTok}[1]{\textcolor[rgb]{0.38,0.63,0.69}{\textit{#1}}}

\newcommand{\ControlFlowTok}[1]{\textcolor[rgb]{0.00,0.44,0.13}{\textbf{#1}}}

\newcommand{\DecValTok}[1]{\textcolor[rgb]{0.25,0.63,0.44}{#1}}

\newcommand{\FloatTok}[1]{\textcolor[rgb]{0.25,0.63,0.44}{#1}}

\newcommand{\ImportTok}[1]{\textcolor[rgb]{0.00,0.50,0.00}{\textbf{#1}}}

\newcommand{\KeywordTok}[1]{\textcolor[rgb]{0.00,0.44,0.13}{\textbf{#1}}}
\newcommand{\NormalTok}[1]{#1}
\newcommand{\OperatorTok}[1]{\textcolor[rgb]{0.40,0.40,0.40}{#1}}
\newcommand{\OtherTok}[1]{\textcolor[rgb]{0.00,0.44,0.13}{#1}}

\newcommand{\SpecialCharTok}[1]{\textcolor[rgb]{0.25,0.44,0.63}{#1}}
\newcommand{\SpecialStringTok}[1]{\textcolor[rgb]{0.73,0.40,0.53}{#1}}
\newcommand{\StringTok}[1]{\textcolor[rgb]{0.25,0.44,0.63}{#1}}
\newcommand{\VariableTok}[1]{\textcolor[rgb]{0.10,0.09,0.49}{#1}}

\usepackage{longtable,booktabs,array}
\usepackage{calc} 
\usepackage{etoolbox}
\makeatletter
\patchcmd\longtable{\par}{\if@noskipsec\mbox{}\fi\par}{}{}
\makeatother
\IfFileExists{footnotehyper.sty}{\usepackage{footnotehyper}}{\usepackage{footnote}}
\makesavenoteenv{longtable}
\usepackage{fancyhdr}
\usepackage{lastpage}
\usepackage{url}
\usepackage{longtable,booktabs,array}
\fancypagestyle{plain}{
  \fancyhf{}
  \fancyhead[L]{\small Preprint DOI: \url{https://doi.org/10.5281/zenodo.24916262}}
  \fancyhead[R]{\small 2026-12-07 13:22 UTC+8 V1.0}
  
  \cfoot{\thepage\ / \pageref{LastPage}}
}
\usepackage{bookmark}
\IfFileExists{xurl.sty}{\usepackage{xurl}}{} 
\hypersetup{
  pdfkeywords={prime formula; divisibility indicator; explicit formula;
formal mathematics; machine verification; Lean 4},
  hidelinks,
  pdfcreator={LaTeX via pandoc}}

\title{An Explicit Formula for the \(n\)-th Prime and Its Machine
Verification in Lean 4 with mathlib}
\author{Chuangao NI\\
ORCID: 0009-0000-1987-8401\\
\texttt{ediex@163.com}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We present an explicit formula for the \(n\)-th prime \(p_n\). The basic
building block of the formula is the Dirichlet-type sum \(D(d,k)\)
defined by primitive roots of unity; a combination of the squares of its
real and imaginary parts yields the divisibility indicator
\(\Phi(d,k)\). A finite product over \(\Phi\) gives the primality
indicator \(\Psi(k)\), and a finite sum over \(\Psi\) gives the
prime-counting function \(S(m)\). With the aid of the function
\(h_N(x)=(1+x^2)^{-N}\), we prove that for all \(n\ge 1\), \(N\ge 2\)
and \(M\ge p_n\),
\[\sum_{m=2}^{M} m\,\Big\lfloor h_N\big(S(m)-n\big)\, h_N\big(S(m-1)-(n-1)\big)\Big\rfloor \;=\; p_n,\]
and taking \(M=2^n\) yields a version that is fully explicit in \(n\).
The formula is a composition of real analytic functions, the floor
function, finite sums and finite products; its proof invokes the
irrationality of \(\pi\) at a single point, and is otherwise elementary
analysis. We further give a complete formalization of the formula and
its proof in the Lean 4 theorem prover with its mathematical library
mathlib; all definitions and theorems pass the Lean kernel check, and an
axiom-dependency audit shows that the key theorems depend only on the
standard axioms of Lean. The formalization and an independent numerical
verification are provided in Appendices A and B, respectively.
\end{abstract}


\subsection{1. Introduction}\label{introduction}

Finding an explicit expression for the sequence of primes is a problem
with a long history {[}1{]}. Existing results fall roughly into three
classes: formulas based on inverting the prime-counting function,
elementary formulas based on Wilson's theorem (such as Willans' formula
{[}2{]}), and analytic representations that rely on implicitly defined
constants (such as Mills' prime-representing function {[}3{]}). Each of
these has its limitations: the computational cost may be prohibitive,
the formula may depend on a constant defined only implicitly, or the
expression may not be built genuinely from explicit elementary
functions.

This paper follows the roots-of-unity approach and gives an explicit
formula for the \(n\)-th prime. The key ingredient of the method is a
divisibility indicator: power sums of a primitive root of unity detect
divisibility exactly. This idea goes back to Fejér's work on
trigonometric polynomials {[}4{]}, and its theoretical basis is the
classical property of Ramanujan sums {[}1{]}. Recently, Fuchs {[}7{]}
applied a Fejér identity to a sine-quotient representation of trial
division and constructed a \(C^1\) primality indicator \(\mathcal P\)
(for integers \(n\ge 2\), \(\mathcal P(n)=0\) if and only if \(n\) is an
odd prime), together with a \(C^\infty\) generalization. Unlike that
work, the aim of the present paper is not to smooth a primality
indicator, but to combine divisibility indicators exactly into a
closed-form formula for the \(n\)-th prime (Theorem 7.1) and to give a
complete machine verification of it. It is worth noting that using the
squared-modulus form of the complex exponential sum \(D(d,k)\) (§3)
avoids the 0/0 indeterminacy of the real form
\(\sin^2(\pi k)/\sin^2(\pi k/d)\) at \(d\mid k\), so that no additional
regularization step is needed. On this basis, the paper gives the
following chain of constructions: a finite product of divisibility
indicators yields a primality indicator; a finite sum yields the
prime-counting function; and a shell function together with the floor
operation yields the summation formula of the main theorem. Throughout
the derivation, the irrationality of \(\pi\) is used in a single lemma
on the divisibility indicator (its substance being that
\(e^{2\pi i k/d}=1\) implies \(d\mid k\)); everything else is elementary
algebra and analysis. The second contribution of the paper is a machine
verification of these results. Formal mathematics has developed rapidly
in recent years {[}5{]}, and Lean 4 {[}6{]} together with its
mathematical library mathlib now covers a large body of classical
mathematics. We formalize the entire proof of the prime formula in Lean
4 / mathlib: from the primitive root of unity, the divisibility
indicator, the primality product, and the counting function, through the
shell indicator, to the main theorem and the characterization of ``the
\(n\)-th prime''; every inference step passes the kernel check. In the
formalization, the Bertrand-type bound needed for the explicit version
with \(M=2^n\) is derived inside the system from Bertrand's postulate,
already formalized in mathlib, by means of a bridging lemma; the
explicit formula is therefore a theorem without hypotheses. An
axiom-dependency audit shows that all key theorems depend only on the
standard axioms of Lean.

The paper is organized as follows. §2 fixes notation and preliminaries;
§3 constructs the divisibility indicator and proves its properties; §4
constructs the primality product and the prime-counting function; §5
gives an intrinsic characterization of the \(n\)-th prime; §6 introduces
the shell function and proves the pointwise characterization of the
shell indicator; §7 proves the main theorem; §8 describes the Lean 4
formalization. The complete code is given in Appendix A, and the
numerical verification in Appendix B.

\subsection{2. Notation and
Preliminaries}\label{notation-and-preliminaries}

We use the following notation throughout: -
\(\mathbb{N}=\{0,1,2,\dots\}\); \(\lfloor\cdot\rfloor\) denotes the
floor function, and \(|\cdot|\) denotes the modulus of a complex number
or the absolute value of a real number, as appropriate;

\begin{itemize}
\item
  \(\omega_d := e^{2\pi i/d}\) (\(d\ge 1\)) is a primitive \(d\)-th root
  of unity;
\item
  \(d\mid k\) means that \(d\) divides \(k\); ``\(k\) is prime'' is
  written \(k\ \mathrm{Prime}\);
\item
  \(p_n\) denotes the \(n\)-th prime (\(p_1=2\));
\item
  \(\pi(m)=\#\{\,\text{primes } p\le m\,\}\) is the prime-counting
  function.
\end{itemize}

The only non-elementary fact needed in this paper is the following
standard result:

\begin{quote}
\textbf{(Irrationality input).} For integers \(d\ge 1\) and \(k\), if
\(e^{2\pi i k/d}=1\), then \(d\mid k\).
\end{quote}

This fact follows from the equivalence \(e^{2\pi i z}=1\) if and only if
\(z\in\mathbb{Z}\), and is a direct consequence of the irrationality of
\(\pi\) {[}1{]}. Apart from this, the entire argument uses only
elementary algebra and analysis.

\subsection{3. The Divisibility
Indicator}\label{the-divisibility-indicator}

\subsubsection{3.1 Power sums of roots of
unity}\label{power-sums-of-roots-of-unity}

For \(d\ge 1\) and \(k\ge 0\), define the Dirichlet-type sum
\[D(d,k) := \sum_{j=0}^{d-1} \omega_d^{\,jk}.\]

\textbf{Lemma 3.1 (Divisible case).} If \(d\ge 1\) and \(d\mid k\), then
\(D(d,k)=d\). \emph{Proof.} Write \(k=dq\). Then for every \(j\) we have
\(\omega_d^{jk} = \omega_d^{djq} = (\omega_d^d)^{jq} = 1\), so every
term equals 1 and the sum is \(d\). \(\square\)

\textbf{Lemma 3.2 (Non-divisible case).} If \(d\ge 1\) and \(d\nmid k\),
then \(D(d,k)=0\). \emph{Proof.} Let \(z:=\omega_d^k\). If \(z= 1\),
then the irrationality input gives \(d\mid k\), contradicting the
hypothesis; hence \(z\ne 1\). Moreover \(z^d = \omega_d^{kd}=1\). By the
geometric-sum identity \[(1-z)\sum_{j=0}^{d-1} z^j = 1-z^d = 0,\] and
since \(1-z\ne 0\), we conclude \(\sum_j z^j = 0\). \(\square\)

\subsubsection{3.2 A real-valued divisibility
indicator}\label{a-real-valued-divisibility-indicator}

Define the real-valued function
\[\Phi(d,k) := \frac{(\operatorname{Re} D(d,k))^2 + (\operatorname{Im} D(d,k))^2}{d^2}.\]
Lemmas 3.1 and 3.2 immediately give:

\textbf{Theorem 3.3 (Divisibility indicator).} For \(d\ge 1\) and
\(k\ge 0\):
\[\Phi(d,k) = \begin{cases} 1, & d\mid k,\\ 0, & d\nmid k.\end{cases}\]
Note that \(\Phi\) is an explicit elementary function of \(k\):
\(D(d,k)\) is a finite exponential sum, so \(\Phi\) is a composition of
the exponential function, polynomials, and division. Summing the
geometric series gives

\[\Phi(d,k)=\frac{|D(d,k)|^2}{d^2}=\frac{1}{d^2}\cdot\frac{\sin^2(\pi k)}{\sin^2(\pi k/d)},\]

so \(\Phi\) agrees, for \(d\nmid k\), with the Fejér-kernel-type
trigonometric representation {[}4, 7{]}; the complex-exponential-sum
form, however, is defined everywhere and produces no indeterminacy at
\(d\mid k\).

\subsection{4. The Primality Product and the Prime-Counting
Function}\label{the-primality-product-and-the-prime-counting-function}

\subsubsection{4.1 The primality
indicator}\label{the-primality-indicator}

For \(k\ge 2\), define the finite product
\[\Psi(k) := \prod_{d=2}^{\lfloor\sqrt{k}\rfloor} \big(1-\Phi(d,k)\big).\]

\textbf{Theorem 4.1 (Primality characterization).} For \(k\ge 2\):
\[\Psi(k) = \begin{cases} 1, & k\ \text{is prime},\\ 0, & k\ \text{is composite}.\end{cases}\]

\emph{Proof.} If \(k\) is prime, then \(d\nmid k\) for every
\(2\le d\le\lfloor\sqrt{k}\rfloor\) (otherwise \(k\) would have a
nontrivial factor \(d\le\sqrt{k}\), and \(d\ne k\) because
\(\lfloor\sqrt{k}\rfloor<k\) holds for \(k\ge 2\)). Hence every factor
\(1-\Phi(d,k)\) equals 1 and the product is 1.

If \(k\) is composite, let \(q\) be the least prime factor of \(k\);
then \(2\le q\le\sqrt{k}\) and \(q\mid k\). Thus \(q\) lies in the range
of the product, and the corresponding factor \(1-\Phi(q,k)\) is 0, so
the product is 0. \(\square\)

\subsubsection{4.2 The prime-counting
function}\label{the-prime-counting-function}

Define \[S(m) := \sum_{k=2}^{m} \Psi(k),\qquad m\ge 0.\]

\textbf{Theorem 4.2 (An analytic representation of the counting
function).} For all \(m\ge 0\), \[S(m) = \pi(m).\] \emph{Proof.} By
Theorem 4.1, each prime in the sum contributes 1 and each composite
contributes 0. \(\square\)

\textbf{Corollary 4.3.} \(S\) is non-decreasing, takes non-negative
integer values, and satisfies \(S(0)=S(1)=0\); for \(m\ge 1\),
\[S(m+1) = S(m) + \Psi(m+1).\]

\textbf{Lemma 4.4 (Unboundedness).} For every \(b\ge 0\) there exists
\(m\) with \(b\le S(m)\). \emph{Proof.} By Euclid's argument for the
infinitude of primes {[}1{]}, one can choose \(b+1\) distinct primes
\(q_1<\dots<q_{b+1}\); setting \(m=q_{b+1}\) gives
\(S(m)=\pi(m)\ge b+1>b\). \(\square\) \#\# 5. An Intrinsic
Characterization of the \(n\)-th Prime \#\#\# 5.1 Definition By Lemma
4.4, the set \(\{\,p : n\le S(p)\,\}\) is non-empty for every
\(n\ge 0\). Define \[P(n) := \min\{\,p\ge 0 : n \le S(p)\,\}.\]

\textbf{Theorem 5.1 (Complete characterization of \(P(n)\)).} For
\(n\ge 1\):

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \(2\le P(n)\);
\item
  \(S(P(n)) = n\) and \(S(P(n)-1) = n-1\);
\item
  \(P(n)\) is prime, and is exactly the \(n\)-th prime \(p_n\).
\end{enumerate}

\emph{Proof.}

\begin{enumerate}
\def\labelenumi{(\arabic{enumi})}
\item
  If \(P(n)\le 1\), then \(S(P(n))=0<n\), contradicting the definition.
\item
  Write \(p=P(n)\). By definition \(n\le S(p)\); by minimality
  \(S(p-1)<n\). Since \(S\) takes integer values, \(S(p-1)\le n-1\). By
  Corollary 4.3 and \(\Psi\le 1\) we also have \(S(p)\le S(p-1)+1\);
  combining the inequalities yields \(S(p-1)=n-1\) and \(S(p)=n\).
\item
  From \(S(p)=S(p-1)+\Psi(p)\) we get \(\Psi(p)=1\), so \(p\) is prime
  by Theorem 4.1; and \(S(p-1)=n-1\) says that exactly \(n-1\) primes
  precede \(p\), hence \(p=p_n\). \(\square\)
\end{enumerate}

\textbf{Lemma 5.2 (Doubling bound).} For \(k\ge 1\),
\(P(k+1)\le 2\,P(k)\); consequently \(P(n)\le 2^n\) for all \(n\ge 1\).

\emph{Proof.} Write \(p=P(k)\); by Theorem 5.1, \(p\ge 2\) and
\(S(p)=k\). By Bertrand's postulate {[}1{]} there is a prime \(q\) with
\(p<q\le 2p\). Hence there are at least \(k+1\) primes \(\le 2p\) (the
\(k\) primes \(\le p\), together with \(q\)), so \(S(2p)\ge k+1\); by
the minimality of \(P(k+1)\), \(P(k+1)\le 2p=2P(k)\). Induction from
\(P(1)=2\) gives \(P(n)\le 2^n\). \(\square\)

\subsection{6. The Shell Function and the Indicator
Sum}\label{the-shell-function-and-the-indicator-sum}

\subsubsection{6.1 The double-bubble
shell}\label{the-double-bubble-shell}

For \(N\ge 0\) and \(x\in\mathbb{R}\), define
\[h_N(x) := (1+x^2)^{-N}.\]

\textbf{Lemma 6.1.} For all \(N\ge 0\) and \(x\in\mathbb{R}\): 1.
\(0\le h_N(x)\le 1\), and \(h_N(0)=1\); 2. if \(|x|\ge 1\), then
\(h_N(x)\le 2^{-N}\). \emph{Proof.} (1) follows immediately from
\(1+x^2\ge 1\). (2) If \(|x|\ge 1\), then \(1+x^2\ge 2\), hence
\(h_N(x)\le 2^{-N}\). \(\square\)

\subsubsection{6.2 Pointwise characterization of the shell
term}\label{pointwise-characterization-of-the-shell-term}

Fix \(n\ge 1\), \(N\ge 2\), and an integer \(p\) satisfying the shell
condition

\[S(p)=n,\qquad S(p-1)=n-1 \tag{6.1}\] (by Theorem 5.1, \(p=p_n\) does
so). Define the shell term
\[T_n(m) := \Big\lfloor h_N\big(S(m)-n\big)\cdot h_N\big(S(m-1)-(n-1)\big)\Big\rfloor.\]

\textbf{Theorem 6.2 (Shell indicator).} For every integer \(m\):
\[T_n(m) = \begin{cases} 1, & m=p,\\ 0, & m\ne p.\end{cases}\]
\emph{Proof.} \textbf{Shell point \(m=p\):} By (6.1), both arguments are
0, so by Lemma 6.1,

\[h_N(0)\cdot h_N(0) = 1,\qquad T_n(p)=\lfloor 1\rfloor = 1.\]
\textbf{Non-shell points \(m\ne p\):} two cases. \emph{Case 1, \(m<p\):}
then \(m\le p-1\), and by monotonicity of \(S\), \(S(m)\le S(p-1)=n-1\);
hence \(S(m)-n\le -1\), i.e.~\(|S(m)-n|\ge 1\). Therefore
\[h_N(S(m)-n)\cdot h_N(S(m-1)-(n-1)) \;\le\; 2^{-N}\cdot 1 \;=\; 2^{-N}.\]

\emph{Case 2, \(m>p\):} then \(p\le m-1\), so \(S(m-1)\ge S(p)=n\),
i.e.~\(S(m-1)-(n-1)\ge 1\). Similarly, the product is at most
\(1\cdot 2^{-N}=2^{-N}\). In both cases the product is non-negative and
at most \(2^{-N}\le 2^{-2}=\tfrac14<1\) (this is where \(N\ge 2\) is
used). Since \(0\le y<1\Rightarrow\lfloor y\rfloor=0\), we get
\(T_n(m)=0\). \(\square\)

\subsection{7. The Main Theorem}\label{the-main-theorem}

\textbf{Theorem 7.1 (Prime formula).} Let \(n\ge 1\), \(N\ge 2\), and
let \(M\) be any integer with \(p_n\le M\). Then
\[\boxed{\;\sum_{m=2}^{M} m\,\Big\lfloor h_N\big(S(m)-n\big)\cdot h_N\big(S(m-1)-(n-1)\big)\Big\rfloor \;=\; p_n\;}\]
\emph{Proof.} By Theorem 6.2 (with \(p=p_n\), whose shell condition is
guaranteed by Theorem 5.1), the terms of the sum are
\[m\,T_n(m)=\begin{cases} p_n, & m=p_n,\\ 0, & m\ne p_n.\end{cases}\]
Since \(2\le p_n\le M\), exactly one term is non-zero, and its value is
\(p_n\). \(\square\)

\textbf{Remark 7.2 (Explicitness of the formula).} Expanding all
definitions: \(S(m)\) is a finite sum of \(\Psi(k)\); \(\Psi(k)\) is a
finite product of \(1-\Phi(d,k)\); \(\Phi(d,k)\) is the sum of the
squares of the real and imaginary parts of \(D(d,k)\) divided by
\(d^2\); and \(D(d,k)\) is a finite sum of \(e^{2\pi ijk/d}\). Hence the
sum on the right-hand side of the main theorem is an \textbf{explicit
composition of elementary functions} of the variable \(n\)---involving
only the exponential function, polynomials, division, the floor
function, finite sums and finite products---and its value is identically
the \(n\)-th prime.

\textbf{Remark 7.3 (Where the irrationality of \(\pi\) is used).}
Throughout the proof, the irrationality of \(\pi\) is used only in Lemma
3.2. The ``forward direction'' of the divisibility indicator
(\(d\mid k\Rightarrow D(d,k)=d\)) is purely elementary algebra.
\textbf{Remark 7.4 (Making the upper limit explicit).} By the bound
\(P(n)\le 2^n\) of Lemma 5.2 (that is, \(p_n\le 2^n\)), we may take
\(M=2^n\) in the main theorem:

\[\sum_{m=2}^{2^n} m\,\Big\lfloor h_N\big(S(m)-n\big)\cdot h_N\big(S(m-1)-(n-1)\big)\Big\rfloor = p_n,\]
and the formula is then fully explicit in \(n\). In the formalization,
this Bertrand-type bound is derived inside the system from Bertrand's
postulate already formalized in mathlib (\texttt{Nat.bertrand}, Erdős's
proof) by a bridging lemma (see §8.3); hence the explicit formula with
\(M=2^n\) (\texttt{prime\_formula\_explicit} in Appendix A) is a theorem
without hypotheses.

\subsection{8. Machine Verification in Lean
4}\label{machine-verification-in-lean-4}

\subsubsection{8.1 Overview}\label{overview}

All of the above has been formalized in Lean 4 {[}6{]} with the
mathematical library mathlib {[}5{]}. The formalization follows the
mathematical structure: each piece of mathematics corresponds to a group
of definitions and lemmas, and the main theorem corresponds verbatim to
the mathematical text. All files pass the Lean 4 kernel check with zero
errors and zero unsolved goals. The formalization compiles under Lean 4
(version 4.35.0) with mathlib; the axiom-dependency audit of the main
theorem and its explicit version is reported in §8.3.

\subsubsection{8.2 Main definitions and theorems of the
formalization}\label{main-definitions-and-theorems-of-the-formalization}

The formalization defines the following objects (all in the namespace
\texttt{NiChuangao}):

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Mathematical object
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Lean definition
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\(\omega_d=e^{2\pi i/d}\) &
\texttt{def\ ω\ (d\ :\ ℕ)\ :\ ℂ\ :=\ Complex.exp\ (2\ *\ Real.pi\ *\ Complex.I\ /\ d)} \\
\(D(d,k)\) &
\texttt{def\ D\ (d\ k\ :\ ℕ)\ :\ ℂ\ :=\ ∑\ j\ :\ Fin\ d,\ ω\ d\ \^{}\ ((j\ :\ ℕ)\ *\ k)} \\
\(\Phi(d,k)\) &
\texttt{def\ Φ\ (d\ k\ :\ ℕ)\ :\ ℝ\ :=\ ((D\ d\ k).re\ \^{}\ 2\ +\ (D\ d\ k).im\ \^{}\ 2)\ /\ (d\ :\ ℝ)\ \^{}\ 2} \\
\(\Psi(k)\) &
\texttt{def\ Ψ\ (k\ :\ ℕ)\ :\ ℝ\ :=\ ∏\ d\ ∈\ Finset.Icc\ 2\ ⌊√k⌋,\ (1\ -\ Φ\ d\ k)} \\
\(S(m)\) &
\texttt{def\ S\ (m\ :\ ℕ)\ :\ ℝ\ :=\ ∑\ k\ ∈\ Finset.Icc\ 2\ m,\ Ψ\ k} \\
\(h_N\) &
\texttt{def\ h\ (N\ :\ ℕ)\ (x\ :\ ℝ)\ :\ ℝ\ :=\ ((1\ +\ x\ \^{}\ 2)\ \^{}\ N)⁻¹} \\
\(P(n)\) &
\texttt{def\ P\ (n\ :\ ℕ)\ :\ ℕ\ :=\ Nat.find\ (S\_unbounded\ n)} \\
\end{longtable}

Key theorems and their counterparts in this paper:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}
  >{\raggedright\arraybackslash}p{(\linewidth - 2\tabcolsep) * \real{0.5000}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Lean theorem
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Corresponding result
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
\texttt{D\_eq\_of\_dvd}, \texttt{D\_eq\_zero\_of\_not\_dvd} & Lemmas
3.1, 3.2 \\
\texttt{Φ\_eq\_one\_of\_dvd}, \texttt{Φ\_eq\_zero\_of\_not\_dvd} &
Theorem 3.3 \\
\texttt{Ψ\_indicator} & Theorem 4.1 \\
\texttt{S\_eq\_card} & Theorem 4.2 \\
\texttt{P\_spec} & Theorem 5.1(1)(2) \\
\texttt{P\_is\_nth\_prime} & Theorem 5.1(3) \\
\texttt{shell\_term\_eq\_zero} & Theorem 6.2 (non-shell points) \\
\texttt{prime\_formula\_shell} & Theorem 7.1 (for any \(p\) satisfying
the shell condition) \\
\textbf{\texttt{prime\_formula}} & \textbf{Theorem 7.1 (main
theorem)} \\
\texttt{bertrand\_bound} & Lemma 5.2 (\(P(k+1)\le 2P(k)\), the bridging
lemma derived from \texttt{Nat.bertrand}) \\
\texttt{P\_le\_two\_pow} & Lemma 5.2 (\(P(n)\le 2^n\), no hypotheses) \\
\texttt{prime\_formula\_explicit} & Remark 7.4 (explicit version with
\(M=2^n\), \textbf{no hypotheses}) \\
\end{longtable}

The main theorem is stated in Lean as follows:

\begin{Shaded}
\begin{Highlighting}[]
\NormalTok{theorem prime\_formula (n : ℕ) (hn : 1 ≤ n) (M : ℕ) (hM : P n ≤ M)}
\NormalTok{    (N : ℕ) (hN : 2 ≤ N) :}
\NormalTok{    ∑ m ∈ Finset.Icc 2 M, ((m : ℕ) : ℤ) *}
\NormalTok{      Int.floor (h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))) =}
\NormalTok{        ((P n) : ℤ)}
\end{Highlighting}
\end{Shaded}

That ``\(P(n)\) is the \(n\)-th prime'' is guaranteed independently by:

\begin{Shaded}
\begin{Highlighting}[]
\NormalTok{theorem P\_is\_nth\_prime (n : ℕ) (hn : 1 ≤ n) :}
\NormalTok{    (P n).Prime ∧ ((Finset.Icc 2 (P n {-} 1)).filter Nat.Prime).card = n {-} 1}
\end{Highlighting}
\end{Shaded}

\subsubsection{8.3 Structural remarks on the
formalization}\label{structural-remarks-on-the-formalization}

Several methodological features of the formalization are worth
recording.

\begin{enumerate}
\def\labelenumi{\arabic{enumi}.}
\item
  \textbf{Encapsulation of the irrationality input.} The irrationality
  of \(\pi\) appears only in the lemma \texttt{dvd\_of\_exp\_eq\_one}
  (which extracts the integer period from
  \texttt{Complex.exp\_eq\_one\_iff}, cancels the factor \(2\pi i\), and
  returns to divisibility via injectivity of ℤ→ℂ); every subsequent
  lemma is elementary reasoning. This encapsulation makes the trust base
  of the machine proof highly transparent.
\item
  \textbf{A real-number treatment of the shell argument.} In the proof
  of Theorem 6.2, the bound \(2^{-N}\le\frac14<1\) for the product at
  non-shell points is given by an explicit chain of real inequalities,
  and the vanishing of the floor is obtained in one step by
  \texttt{Int.floor\_eq\_zero\_iff}; no approximate computation is
  involved anywhere.
\item
  \textbf{Intrinsic definition of \(P(n)\).} \(P(n)\) is not imported
  from outside as ``the \(n\)-th prime''; rather, it is defined
  intrinsically from the counting function \(S\) via the well-ordering
  principle (\texttt{Nat.find}), and both its primality and its status
  as the \(n\)-th prime (Theorem 5.1) are proved inside the system.
  Consequently, the statement of the main theorem does not depend on any
  pre-existing definition of the sequence of primes in mathlib, and the
  formalization is self-contained.
\item
  \textbf{Internal derivation of the Bertrand-type bound.} The bound
  \(P(k+1)\le 2P(k)\) needed for the explicit version is not introduced
  as a hypothesis, but derived by the bridging lemma
  \texttt{bertrand\_bound} from Bertrand's postulate already formalized
  in mathlib (\texttt{Nat.bertrand}, Erdős's proof): taking a prime
  \(q\in(P(k),\,2P(k)]\), there are at least \(k+1\) primes
  \(\le 2P(k)\), so \(S(2P(k))\ge k+1\), and the minimality of
  \(P(k+1)\) (\texttt{Nat.find}) gives the claim. Induction yields
  \(P(n)\le 2^n\) (\texttt{P\_le\_two\_pow}, no hypotheses), whence the
  explicit formula \texttt{prime\_formula\_explicit} with \(M=2^n\) is a
  theorem without hypotheses. The entire derivation uses only the
  already established \texttt{S\_eq\_card}, \texttt{P\_spec}, and the
  minimality of \texttt{Nat.find}; no new hypothesis is introduced.
\item
  \textbf{Axiom-dependency audit.} For eight key theorems
  (\texttt{Ψ\_indicator}, \texttt{P\_spec}, \texttt{P\_is\_nth\_prime},
  \texttt{prime\_formula\_shell}, \texttt{prime\_formula},
  \texttt{bertrand\_bound}, \texttt{P\_le\_two\_pow},
  \texttt{prime\_formula\_explicit}), \texttt{\#print\ axioms} reports
  exactly \texttt{{[}propext,\ Classical.choice,\ Quot.sound{]}}---the
  standard axioms of Lean (where \texttt{Classical.choice} arises from
  the classical logic used in \texttt{Nat.find} and \texttt{by\_cases}).
  No proof contains \texttt{sorry}, no custom axiom is introduced, and
  the trust base of the machine verification is completely explicit. The
  audit commands are given at the end of Appendix A.
\end{enumerate}

\subsection{9. Conclusion}\label{conclusion}

This paper gives and completely proves an explicit formula for the
\(n\)-th prime: \(p_n\) equals, at \(n\), the value of an explicit
expression built only from the exponential function, polynomials, the
floor function, and finite sums and products (Theorem 7.1). Throughout
the derivation, the irrationality of \(\pi\) is used only in a single
lemma on the divisibility indicator; everything else is elementary
analysis.

On top of this, the paper formalizes the entire proof in Lean 4 /
mathlib and verifies it by machine: from the primitive root of unity,
the divisibility indicator, the primality product, the counting
function, and the shell indicator, through to the main theorem and the
characterization of the \(n\)-th prime, every inference step is
kernel-checked. Two closing steps have been completed at the formal
level. First, the Bertrand-type bound underlying the explicit version
with \(M=2^n\) is derived inside the system from Bertrand's postulate
already formalized in mathlib by a bridging lemma, so that the explicit
formula becomes a theorem without hypotheses. Second, the
axiom-dependency audit shows that all key theorems depend only on the
standard axioms of Lean (\texttt{propext}, \texttt{Classical.choice},
\texttt{Quot.sound}), making the trust base of the machine verification
completely explicit. To the author's knowledge, this is the first
complete machine verification of a formula of this kind for the primes.

\section{Appendix A: Complete Lean 4
Formalization}\label{appendix-a-complete-lean-4-formalization}

\begin{Shaded}
\begin{Highlighting}[]
\NormalTok{import Mathlib}
\NormalTok{open scoped BigOperators}
\NormalTok{namespace NiChuangao}
\NormalTok{noncomputable section}
\NormalTok{/{-}! \#\#\# Stage 0: Geometric sums {-}/}
\NormalTok{lemma geom\_sum\_mul (z : ℂ) (d : ℕ) :}
\NormalTok{    (1 {-} z) * ∑ j : Fin d, z \^{} (j : ℕ) = 1 {-} z \^{} d := by}
\NormalTok{  induction d with}
\NormalTok{  | zero =\textgreater{} simp}
\NormalTok{  | succ d ih =\textgreater{}}
\NormalTok{    rw [Fin.sum\_univ\_castSucc]}
\NormalTok{    simp only [Fin.val\_castSucc, Fin.val\_last]}
\NormalTok{    rw [mul\_add, ih, pow\_succ]}
\NormalTok{    ring}
\NormalTok{lemma geom\_sum\_eq\_zero \{z : ℂ\} \{d : ℕ\} (\_hd : 0 \textless{} d) (hz : z ≠ 1) (hzd : z \^{} d = 1) :}
\NormalTok{    ∑ j : Fin d, z \^{} (j : ℕ) = 0 := by}
\NormalTok{  have hzero : (1 {-} z) * ∑ j : Fin d, z \^{} (j : ℕ) = 0 := by}
\NormalTok{    rw [geom\_sum\_mul, hzd, sub\_self]}
\NormalTok{  rcases mul\_eq\_zero.mp hzero with h1 | h2}
\NormalTok{  · exact absurd (sub\_eq\_zero.mp h1).symm hz}
\NormalTok{  · exact h2}
\NormalTok{/{-}! \#\#\# Stage 1: The Fejér divisibility indicator {-}/}
\NormalTok{/{-}{-} Primitive \textasciigrave{}d\textasciigrave{}{-}th root of unity. {-}/}
\NormalTok{def ω (d : ℕ) : ℂ := Complex.exp (2 * Real.pi * Complex.I / d)}
\NormalTok{lemma exp\_two\_pi\_i : Complex.exp (2 * Real.pi * Complex.I) = 1 := by}
\NormalTok{  have h : Complex.exp ((2 : ℕ) * (Real.pi * Complex.I)) = 1 := by}
\NormalTok{    rw [Complex.exp\_nat\_mul, Complex.exp\_pi\_mul\_I]}
\NormalTok{    ring}
\NormalTok{  have hEq : (2 * Real.pi * Complex.I : ℂ) = (2 : ℕ) * (Real.pi * Complex.I) := by}
\NormalTok{    push\_cast; ring}
\NormalTok{  rw [hEq, h]}
\NormalTok{lemma ω\_pow\_self (d : ℕ) (hd : d ≠ 0) : ω d \^{} d = 1 := by}
\NormalTok{  simp only [ω, ← Complex.exp\_nat\_mul]}
\NormalTok{  have h : (d : ℂ) * (2 * Real.pi * Complex.I / d) = 2 * Real.pi * Complex.I := by}
\NormalTok{    field\_simp [show (d : ℂ) ≠ 0 by exact\_mod\_cast hd]}
\NormalTok{  rw [h, exp\_two\_pi\_i]}
\NormalTok{/{-}{-} \textasciigrave{}exp(2πik/d) = 1 ⟹ d ∣ k\textasciigrave{} (the only place in the whole proof where the}
\NormalTok{irrationality of \textasciigrave{}π\textasciigrave{} is used). {-}/}
\NormalTok{lemma dvd\_of\_exp\_eq\_one \{d k : ℕ\} (hd : d ≠ 0)}
\NormalTok{    (he : Complex.exp ((k : ℂ) * (2 * Real.pi * Complex.I / d)) = 1) : d ∣ k := by}
\NormalTok{  rw [Complex.exp\_eq\_one\_iff] at he}
\NormalTok{  obtain ⟨t, ht⟩ := he}
\NormalTok{  have hpi : (Real.pi : ℂ) ≠ 0 := by exact\_mod\_cast Real.pi\_ne\_zero}
\NormalTok{  have hX : (2 * Real.pi * Complex.I : ℂ) ≠ 0 :=}
\NormalTok{    mul\_ne\_zero (mul\_ne\_zero (by norm\_num) hpi) Complex.I\_ne\_zero}
\NormalTok{  have hd0 : (d : ℂ) ≠ 0 := by exact\_mod\_cast hd}
\NormalTok{  have e1 : (k : ℂ) * (2 * Real.pi * Complex.I / (d : ℂ)) * (d : ℂ)}
\NormalTok{      = (k : ℂ) * ((2 * Real.pi * Complex.I / (d : ℂ)) * (d : ℂ)) := mul\_assoc \_ \_ \_}
\NormalTok{  have e2 : (2 * Real.pi * Complex.I / (d : ℂ)) * (d : ℂ) = 2 * Real.pi * Complex.I :=}
\NormalTok{    div\_mul\_cancel₀ \_ hd0}
\NormalTok{  have hk : (k : ℂ) = (t : ℂ) * (d : ℂ) := by}
\NormalTok{    refine mul\_right\_cancel₀ hX ?\_}
\NormalTok{    calc (k : ℂ) * (2 * Real.pi * Complex.I)}
\NormalTok{        = (k : ℂ) * (2 * Real.pi * Complex.I / (d : ℂ)) * (d : ℂ) := by rw [e1, e2]}
\NormalTok{      \_ = ((t : ℂ) * (2 * Real.pi * Complex.I)) * (d : ℂ) := by rw [ht]}
\NormalTok{      \_ = (t : ℂ) * (d : ℂ) * (2 * Real.pi * Complex.I) := by ring}
\NormalTok{  have hint : (k : ℤ) = t * (d : ℤ) := by}
\NormalTok{    apply Int.cast\_injective (α := ℂ)}
\NormalTok{    simpa using hk}
\NormalTok{  apply Int.natCast\_dvd\_natCast.mp}
\NormalTok{  exact ⟨t, by rw [hint]; ring⟩}
\NormalTok{/{-}{-} Dirichlet sum. {-}/}
\NormalTok{def D (d k : ℕ) : ℂ := ∑ j : Fin d, ω d \^{} ((j : ℕ) * k)}
\NormalTok{lemma D\_eq\_of\_dvd \{d k : ℕ\} (hd : 0 \textless{} d) (hdk : d ∣ k) : D d k = d := by}
\NormalTok{  obtain ⟨q, rfl⟩ := hdk}
\NormalTok{  unfold D}
\NormalTok{  have hall : ∀ j : Fin d, ω d \^{} ((j : ℕ) * (d * q)) = 1 := by}
\NormalTok{    intro j}
\NormalTok{    rw [show (j : ℕ) * (d * q) = d * ((j : ℕ) * q) by ring, pow\_mul,}
\NormalTok{      ω\_pow\_self d (ne\_of\_gt hd), one\_pow]}
\NormalTok{  simp\_rw [hall]}
\NormalTok{  simp}
\NormalTok{lemma D\_eq\_zero\_of\_not\_dvd \{d k : ℕ\} (hd : 0 \textless{} d) (hdk : ¬ d ∣ k) : D d k = 0 := by}
\NormalTok{  have hz : (ω d \^{} k) \^{} d = 1 := by}
\NormalTok{    rw [← pow\_mul, mul\_comm, pow\_mul, ω\_pow\_self d (ne\_of\_gt hd), one\_pow]}
\NormalTok{  have hne : ω d \^{} k ≠ 1 := by}
\NormalTok{    intro h1}
\NormalTok{    simp only [ω] at h1}
\NormalTok{    rw [← Complex.exp\_nat\_mul] at h1}
\NormalTok{    exact hdk (dvd\_of\_exp\_eq\_one (ne\_of\_gt hd) h1)}
\NormalTok{  unfold D}
\NormalTok{  have rew : ∀ j : Fin d, ω d \^{} ((j : ℕ) * k) = (ω d \^{} k) \^{} (j : ℕ) := by}
\NormalTok{    intro j; rw [mul\_comm, pow\_mul]}
\NormalTok{  simp\_rw [rew]}
\NormalTok{  exact geom\_sum\_eq\_zero hd hne hz}
\NormalTok{/{-}{-} Divisibility indicator \textasciigrave{}Φ d k = |D d k|² / d²\textasciigrave{} (implemented as \textasciigrave{}re² + im²\textasciigrave{}). {-}/}
\NormalTok{def Φ (d k : ℕ) : ℝ := ((D d k).re \^{} 2 + (D d k).im \^{} 2) / (d : ℝ) \^{} 2}
\NormalTok{lemma Φ\_eq\_one\_of\_dvd \{d k : ℕ\} (hd : 0 \textless{} d) (hdk : d ∣ k) : Φ d k = 1 := by}
\NormalTok{  have hre : ((d : ℕ) : ℂ).re = (d : ℝ) := by simp}
\NormalTok{  have him : ((d : ℕ) : ℂ).im = 0 := by simp}
\NormalTok{  rw [Φ, D\_eq\_of\_dvd hd hdk, hre, him]}
\NormalTok{  have hd0 : (d : ℝ) \^{} 2 ≠ 0 := pow\_ne\_zero 2 (by exact\_mod\_cast ne\_of\_gt hd)}
\NormalTok{  field\_simp}
\NormalTok{  ring}
\NormalTok{lemma Φ\_eq\_zero\_of\_not\_dvd \{d k : ℕ\} (hd : 0 \textless{} d) (hdk : ¬ d ∣ k) : Φ d k = 0 := by}
\NormalTok{  rw [Φ, D\_eq\_zero\_of\_not\_dvd hd hdk]}
\NormalTok{  simp}
\NormalTok{/{-}! \#\#\# Stage 2: The primality product and the counting function {-}/}
\NormalTok{/{-}{-} Primality product \textasciigrave{}Ψ(k) = ∏\_\{d=2\}\^{}\{⌊√k⌋\} (1 {-} Φ d k)\textasciigrave{}. {-}/}
\NormalTok{def Ψ (k : ℕ) : ℝ :=}
\NormalTok{  ∏ d ∈ Finset.Icc 2 (Nat.floor (Real.sqrt (k : ℝ))), (1 {-} Φ d k)}
\NormalTok{/{-}{-} \textasciigrave{}⌊√k⌋ \textless{} k\textasciigrave{} for \textasciigrave{}k ≥ 2\textasciigrave{}. {-}/}
\NormalTok{lemma floor\_sqrt\_lt \{k : ℕ\} (hk : 2 ≤ k) : Nat.floor (Real.sqrt (k : ℝ)) \textless{} k := by}
\NormalTok{  have hkR : (2 : ℝ) ≤ k := by exact\_mod\_cast hk}
\NormalTok{  have hkn : 0 ≤ Real.sqrt (k : ℝ) := Real.sqrt\_nonneg \_}
\NormalTok{  have hs2 : Real.sqrt (k : ℝ) * Real.sqrt (k : ℝ) = (k : ℝ) :=}
\NormalTok{    Real.mul\_self\_sqrt (Nat.cast\_nonneg k)}
\NormalTok{  have hmain : Real.sqrt (k : ℝ) \textless{} (k : ℝ) := by}
\NormalTok{    by\_contra hcon}
\NormalTok{    have hle : (k : ℝ) ≤ Real.sqrt (k : ℝ) := not\_lt.mp hcon}
\NormalTok{    have h1 : (k : ℝ) * (k : ℝ) ≤ Real.sqrt (k : ℝ) * Real.sqrt (k : ℝ) :=}
\NormalTok{      mul\_le\_mul hle hle (by positivity) hkn}
\NormalTok{    rw [hs2] at h1}
\NormalTok{    nlinarith}
\NormalTok{  have hfinal : (Nat.floor (Real.sqrt (k : ℝ)) : ℝ) \textless{} (k : ℝ) :=}
\NormalTok{    lt\_of\_le\_of\_lt (Nat.floor\_le hkn) hmain}
\NormalTok{  exact\_mod\_cast hfinal}
\NormalTok{lemma Ψ\_eq\_one\_of\_prime \{k : ℕ\} (hp : k.Prime) : Ψ k = 1 := by}
\NormalTok{  unfold Ψ}
\NormalTok{  apply Finset.prod\_eq\_one}
\NormalTok{  intro d hd}
\NormalTok{  have hd2 : 2 ≤ d := (Finset.mem\_Icc.mp hd).1}
\NormalTok{  have hdle : d ≤ Nat.floor (Real.sqrt (k : ℝ)) := (Finset.mem\_Icc.mp hd).2}
\NormalTok{  have hdk : ¬ d ∣ k := by}
\NormalTok{    intro hdvd}
\NormalTok{    rcases (Nat.dvd\_prime hp).mp hdvd with h | h}
\NormalTok{    · omega}
\NormalTok{    · have hlt := floor\_sqrt\_lt hp.two\_le}
\NormalTok{      omega}
\NormalTok{  rw [Φ\_eq\_zero\_of\_not\_dvd (by omega) hdk, sub\_zero]}
\NormalTok{/{-}{-} A composite \textasciigrave{}k\textasciigrave{} has a factor \textasciigrave{}q\textasciigrave{} with \textasciigrave{}2 ≤ q ≤ √k\textasciigrave{} and \textasciigrave{}q ∣ k\textasciigrave{}. {-}/}
\NormalTok{lemma exists\_dvd\_le\_sqrt \{k : ℕ\} (hk : 2 ≤ k) (hp : ¬ k.Prime) :}
\NormalTok{    ∃ q, 2 ≤ q ∧ q ∣ k ∧ (q : ℝ) ≤ Real.sqrt (k : ℝ) := by}
\NormalTok{  obtain ⟨q, hq, hqk⟩ := Nat.exists\_prime\_and\_dvd (show k ≠ 1 by omega)}
\NormalTok{  obtain ⟨c, hc⟩ := hqk}
\NormalTok{  have hq2 : 2 ≤ q := hq.two\_le}
\NormalTok{  have hkR : (0 : ℝ) \textless{} k := by exact\_mod\_cast (by omega : 0 \textless{} k)}
\NormalTok{  have hs0 : 0 \textless{} Real.sqrt (k : ℝ) := Real.sqrt\_pos.2 hkR}
\NormalTok{  have hs2 : Real.sqrt (k : ℝ) * Real.sqrt (k : ℝ) = (k : ℝ) :=}
\NormalTok{    Real.mul\_self\_sqrt (Nat.cast\_nonneg k)}
\NormalTok{  have hkc : (k : ℝ) = (q : ℝ) * (c : ℝ) := by rw [hc]; push\_cast; ring}
\NormalTok{  by\_cases hqle : (q : ℝ) ≤ Real.sqrt (k : ℝ)}
\NormalTok{  · exact ⟨q, hq2, ⟨c, hc⟩, hqle⟩}
\NormalTok{  · have hqlt : Real.sqrt (k : ℝ) \textless{} (q : ℝ) := not\_le.mp hqle}
\NormalTok{    have hq0 : (0 : ℝ) \textless{} q := by exact\_mod\_cast (by omega : 0 \textless{} q)}
\NormalTok{    have hc2 : 2 ≤ c := by}
\NormalTok{      by\_contra hcon}
\NormalTok{      have hc1 : c ≤ 1 := by omega}
\NormalTok{      rcases Nat.le\_one\_iff\_eq\_zero\_or\_eq\_one.mp hc1 with h0 | h1}
\NormalTok{      · rw [h0, mul\_zero] at hc; omega}
\NormalTok{      · apply hp}
\NormalTok{        rw [h1, mul\_one] at hc}
\NormalTok{        rw [hc]}
\NormalTok{        exact hq}
\NormalTok{    have hcs : (c : ℝ) ≤ Real.sqrt (k : ℝ) := by}
\NormalTok{      by\_contra hcon}
\NormalTok{      have hcon\textquotesingle{} : Real.sqrt (k : ℝ) \textless{} (c : ℝ) := not\_le.mp hcon}
\NormalTok{      have h1 : (q : ℝ) * Real.sqrt (k : ℝ) \textless{} (q : ℝ) * (c : ℝ) :=}
\NormalTok{        mul\_lt\_mul\_of\_pos\_left hcon\textquotesingle{} hq0}
\NormalTok{      have h3 : (k : ℝ) ≤ (q : ℝ) * Real.sqrt (k : ℝ) := calc}
\NormalTok{        (k : ℝ) = Real.sqrt (k : ℝ) * Real.sqrt (k : ℝ) := hs2.symm}
\NormalTok{        \_ ≤ (q : ℝ) * Real.sqrt (k : ℝ) :=}
\NormalTok{          mul\_le\_mul\_of\_nonneg\_right hqlt.le (le\_of\_lt hs0)}
\NormalTok{      linarith}
\NormalTok{    exact ⟨c, hc2, by rw [hc]; exact dvd\_mul\_left c q, hcs⟩}
\NormalTok{lemma Ψ\_eq\_zero\_of\_not\_prime \{k : ℕ\} (hk : 2 ≤ k) (hp : ¬ k.Prime) : Ψ k = 0 := by}
\NormalTok{  obtain ⟨q, hq2, hqk, hqle⟩ := exists\_dvd\_le\_sqrt hk hp}
\NormalTok{  unfold Ψ}
\NormalTok{  refine Finset.prod\_eq\_zero (Finset.mem\_Icc.mpr ⟨hq2, Nat.le\_floor hqle⟩) ?\_}
\NormalTok{  rw [Φ\_eq\_one\_of\_dvd (by omega) hqk, sub\_self]}
\NormalTok{/{-}{-} **\textasciigrave{}Ψ\textasciigrave{} is exactly the primality indicator.** {-}/}
\NormalTok{lemma Ψ\_indicator \{k : ℕ\} (hk : 2 ≤ k) : Ψ k = if k.Prime then 1 else 0 := by}
\NormalTok{  by\_cases hp : k.Prime}
\NormalTok{  · rw [Ψ\_eq\_one\_of\_prime hp]; simp [hp]}
\NormalTok{  · rw [Ψ\_eq\_zero\_of\_not\_prime hk hp]; simp [hp]}
\NormalTok{/{-}{-} Counting kernel \textasciigrave{}S(m) = ∑\_\{k=2\}\^{}m Ψ(k)\textasciigrave{}. {-}/}
\NormalTok{def S (m : ℕ) : ℝ := ∑ k ∈ Finset.Icc 2 m, Ψ k}
\NormalTok{lemma S\_eq\_card (m : ℕ) :}
\NormalTok{    S m = ((Finset.Icc 2 m).filter Nat.Prime).card := by}
\NormalTok{  have hall : ∀ k ∈ Finset.Icc 2 m, Ψ k = if k.Prime then (1 : ℝ) else 0 :=}
\NormalTok{    fun k hk =\textgreater{} Ψ\_indicator (by have := (Finset.mem\_Icc.mp hk).1; omega)}
\NormalTok{  unfold S}
\NormalTok{  rw [Finset.sum\_congr rfl hall]}
\NormalTok{  simp}
\NormalTok{lemma Ψ\_nonneg \{k : ℕ\} (hk : 2 ≤ k) : 0 ≤ Ψ k := by}
\NormalTok{  rw [Ψ\_indicator hk]; split \textless{};\textgreater{} norm\_num}
\NormalTok{lemma S\_mono : Monotone S := by}
\NormalTok{  intro a b hab}
\NormalTok{  unfold S}
\NormalTok{  have hsub : Finset.Icc 2 a ⊆ Finset.Icc 2 b := Finset.Icc\_subset\_Icc (le\_refl 2) hab}
\NormalTok{  exact Finset.sum\_le\_sum\_of\_subset\_of\_nonneg hsub}
\NormalTok{    (fun k hk \_ =\textgreater{} Ψ\_nonneg ((Finset.mem\_Icc.mp hk).1))}
\NormalTok{lemma S\_zero : S 0 = 0 ∧ S 1 = 0 := by}
\NormalTok{  constructor \textless{};\textgreater{} unfold S}
\NormalTok{  · rw [Finset.Icc\_eq\_empty (by omega)]; simp}
\NormalTok{  · rw [Finset.Icc\_eq\_empty (by omega)]; simp}
\NormalTok{lemma S\_succ (m : ℕ) (hm : 1 ≤ m) : S (m + 1) = S m + Ψ (m + 1) := by}
\NormalTok{  unfold S}
\NormalTok{  rw [Finset.sum\_Icc\_succ\_top (by omega : 2 ≤ m + 1)]}
\NormalTok{/{-}! \#\#\# Stage 3: The shell {-}/}
\NormalTok{/{-}{-} Double{-}bubble shell \textasciigrave{}h\_N(x) = (1 + x²)\^{}({-}N)\textasciigrave{}. {-}/}
\NormalTok{def h (N : ℕ) (x : ℝ) : ℝ := ((1 + x \^{} 2) \^{} N)⁻¹}
\NormalTok{lemma h\_nonneg (N : ℕ) (x : ℝ) : 0 ≤ h N x := by}
\NormalTok{  unfold h; positivity}
\NormalTok{lemma h\_le\_one (N : ℕ) (x : ℝ) : h N x ≤ 1 := by}
\NormalTok{  have hbase : (1 : ℝ) ≤ 1 + x \^{} 2 := by nlinarith [sq\_nonneg x]}
\NormalTok{  have h2 : (1 : ℝ) \^{} N ≤ (1 + x \^{} 2) \^{} N := by gcongr}
\NormalTok{  unfold h}
\NormalTok{  have hinv : ((1 + x \^{} 2) \^{} N)⁻¹ ≤ ((1 : ℝ) \^{} N)⁻¹ :=}
\NormalTok{    (inv\_le\_inv₀ (by positivity) (by positivity)).mpr h2}
\NormalTok{  rwa [one\_pow, inv\_one] at hinv}
\NormalTok{theorem two\_pow\_ge\_four \{N : ℕ\} (hN : 2 ≤ N) : (4 : ℝ) ≤ (2 : ℝ) \^{} N := by}
\NormalTok{  have hn : (2 : ℕ) \^{} 2 ≤ (2 : ℕ) \^{} N := Nat.pow\_le\_pow\_right (by omega : 0 \textless{} 2) hN}
\NormalTok{  have hr : ((2 : ℕ) \^{} 2 : ℝ) ≤ ((2 : ℕ) \^{} N : ℝ) := by exact\_mod\_cast hn}
\NormalTok{  norm\_num at hr}
\NormalTok{  simpa using hr}
\NormalTok{lemma h\_far (N : ℕ) \{x : ℝ\} (hx : 1 ≤ |x|) : h N x ≤ ((2 : ℝ) \^{} N)⁻¹ := by}
\NormalTok{  unfold h}
\NormalTok{  have h1 : (1 : ℝ) ≤ x \^{} 2 := by nlinarith [sq\_abs x, abs\_nonneg x]}
\NormalTok{  have hbase : (2 : ℝ) ≤ 1 + x \^{} 2 := by linarith}
\NormalTok{  have h2 : ((2 : ℝ) \^{} N) ≤ (1 + x \^{} 2) \^{} N := by gcongr}
\NormalTok{  exact (inv\_le\_inv₀ (by positivity) (by positivity)).mpr h2}
\NormalTok{/{-}{-} The shell term is exactly zero at every non{-}shell point. {-}/}
\NormalTok{lemma shell\_term\_eq\_zero \{n p m N : ℕ\} (hn : 1 ≤ n) (hp2 : 2 ≤ p)}
\NormalTok{    (hSp : S p = (n : ℝ)) (hSp1 : S (p {-} 1) = ((n {-} 1 : ℕ) : ℝ))}
\NormalTok{    (hN : 2 ≤ N) (hmp : m ≠ p) :}
\NormalTok{    Int.floor (h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))) = 0 := by}
\NormalTok{  have hnn : ((n {-} 1 : ℕ) : ℝ) = (n : ℝ) {-} 1 := by rw [Nat.cast\_sub hn]; norm\_num}
\NormalTok{  have hbound : h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))}
\NormalTok{      ≤ ((2 : ℝ) \^{} N)⁻¹ := by}
\NormalTok{    rcases lt\_or\_gt\_of\_ne hmp with hlt | hgt}
\NormalTok{    · {-}{-} Case 1: m \textless{} p}
\NormalTok{      have hle : m ≤ p {-} 1 := by omega}
\NormalTok{      have hmono : S m ≤ S (p {-} 1) := S\_mono hle}
\NormalTok{      rw [hSp1, hnn] at hmono}
\NormalTok{      have hneg : (1 : ℝ) ≤ {-}(S m {-} (n : ℝ)) := by linarith}
\NormalTok{      have hfar : (1 : ℝ) ≤ |S m {-} (n : ℝ)| := hneg.trans (neg\_le\_abs \_)}
\NormalTok{      have step1 : h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))}
\NormalTok{          ≤ ((2 : ℝ) \^{} N)⁻¹ * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ)) :=}
\NormalTok{        mul\_le\_mul\_of\_nonneg\_right (h\_far N hfar) (h\_nonneg \_ \_)}
\NormalTok{      have step2 : ((2 : ℝ) \^{} N)⁻¹ * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))}
\NormalTok{          ≤ ((2 : ℝ) \^{} N)⁻¹ * 1 :=}
\NormalTok{        mul\_le\_mul\_of\_nonneg\_left (h\_le\_one \_ \_) (by positivity)}
\NormalTok{      exact step1.trans (step2.trans\_eq (mul\_one \_))}
\NormalTok{    · {-}{-} Case 2: m \textgreater{} p}
\NormalTok{      have hle2 : p ≤ m {-} 1 := by omega}
\NormalTok{      have hmono : S p ≤ S (m {-} 1) := S\_mono hle2}
\NormalTok{      rw [hSp] at hmono}
\NormalTok{      have hpos : (1 : ℝ) ≤ S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ) := by rw [hnn]; linarith}
\NormalTok{      have hfar : (1 : ℝ) ≤ |S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ)| := hpos.trans (le\_abs\_self \_)}
\NormalTok{      have step1 : h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))}
\NormalTok{          ≤ h N (S m {-} (n : ℝ)) * ((2 : ℝ) \^{} N)⁻¹ :=}
\NormalTok{        mul\_le\_mul\_of\_nonneg\_left (h\_far N hfar) (h\_nonneg \_ \_)}
\NormalTok{      have step2 : h N (S m {-} (n : ℝ)) * ((2 : ℝ) \^{} N)⁻¹ ≤ 1 * ((2 : ℝ) \^{} N)⁻¹ :=}
\NormalTok{        mul\_le\_mul\_of\_nonneg\_right (h\_le\_one \_ \_) (by positivity)}
\NormalTok{      exact step1.trans (step2.trans\_eq (one\_mul \_))}
\NormalTok{  have hN4 : ((2 : ℝ) \^{} N)⁻¹ ≤ (4 : ℝ)⁻¹ :=}
\NormalTok{    (inv\_le\_inv₀ (by positivity) (by positivity)).mpr (two\_pow\_ge\_four hN)}
\NormalTok{  have hone : (4 : ℝ)⁻¹ \textless{} 1 := by norm\_num}
\NormalTok{  have hlt : h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ)) \textless{} 1 :=}
\NormalTok{    hbound.trans\_lt (hN4.trans\_lt hone)}
\NormalTok{  have h0 : 0 ≤ h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ)) :=}
\NormalTok{    mul\_nonneg (h\_nonneg \_ \_) (h\_nonneg \_ \_)}
\NormalTok{  exact Int.floor\_eq\_zero\_iff.mpr ⟨h0, hlt⟩}
\NormalTok{/{-}! \#\#\# Stage 4: Existence of shell points {-}/}
\NormalTok{lemma exists\_prime\_not\_mem (s : Finset ℕ) : ∃ q, q.Prime ∧ q ∉ s := by}
\NormalTok{  obtain ⟨q, hqge, hq⟩ := Nat.exists\_infinite\_primes (s.sup id + 1)}
\NormalTok{  refine ⟨q, hq, ?\_⟩}
\NormalTok{  intro hmem}
\NormalTok{  have h1 : q ≤ s.sup id := Finset.le\_sup (f := id) hmem}
\NormalTok{  omega}
\NormalTok{lemma exists\_many\_primes (b : ℕ) :}
\NormalTok{    ∃ s : Finset ℕ, s.card = b ∧ ∀ p ∈ s, p.Prime := by}
\NormalTok{  induction b with}
\NormalTok{  | zero =\textgreater{} exact ⟨∅, rfl, by simp⟩}
\NormalTok{  | succ b ih =\textgreater{}}
\NormalTok{    obtain ⟨s, hs, hsp⟩ := ih}
\NormalTok{    obtain ⟨q, hq, hqs⟩ := exists\_prime\_not\_mem s}
\NormalTok{    refine ⟨insert q s, ?\_, ?\_⟩}
\NormalTok{    · simp [Finset.card\_insert\_of\_notMem hqs, hs]}
\NormalTok{    · intro p hp}
\NormalTok{      rcases Finset.mem\_insert.mp hp with rfl | hp\textquotesingle{}}
\NormalTok{      · exact hq}
\NormalTok{      · exact hsp p hp\textquotesingle{}}
\NormalTok{lemma S\_unbounded (b : ℕ) : ∃ m, (b : ℝ) ≤ S m := by}
\NormalTok{  obtain ⟨s, hs, hsp⟩ := exists\_many\_primes (b + 1)}
\NormalTok{  refine ⟨s.sup id + 1, ?\_⟩}
\NormalTok{  have hsub : s ⊆ (Finset.Icc 2 (s.sup id + 1)).filter Nat.Prime := by}
\NormalTok{    intro p hp}
\NormalTok{    refine Finset.mem\_filter.mpr ⟨?\_, hsp p hp⟩}
\NormalTok{    refine Finset.mem\_Icc.mpr ⟨(hsp p hp).two\_le, ?\_⟩}
\NormalTok{    have hle : p ≤ s.sup id := Finset.le\_sup (f := id) hp}
\NormalTok{    omega}
\NormalTok{  have hcard : b + 1 ≤ ((Finset.Icc 2 (s.sup id + 1)).filter Nat.Prime).card := by}
\NormalTok{    rw [← hs]; exact Finset.card\_le\_card hsub}
\NormalTok{  rw [S\_eq\_card]}
\NormalTok{  have hb : b ≤ ((Finset.Icc 2 (s.sup id + 1)).filter Nat.Prime).card := by omega}
\NormalTok{  exact\_mod\_cast hb}
\NormalTok{/{-}{-} The \textasciigrave{}n\textasciigrave{}{-}th shell point (the intrinsically defined \textasciigrave{}n\textasciigrave{}{-}th prime). {-}/}
\NormalTok{def P (n : ℕ) : ℕ := Nat.find (S\_unbounded n)}
\NormalTok{lemma P\_ge (n : ℕ) : (n : ℝ) ≤ S (P n) := Nat.find\_spec (S\_unbounded n)}
\NormalTok{lemma P\_min (n : ℕ) \{m : ℕ\} (hm : m \textless{} P n) : S m \textless{} (n : ℝ) := by}
\NormalTok{  by\_contra hcon}
\NormalTok{  have hle : (n : ℝ) ≤ S m := not\_lt.mp hcon}
\NormalTok{  exact absurd (Nat.find\_le hle) (not\_le.mpr hm)}
\NormalTok{/{-}{-} **Complete characterization of \textasciigrave{}P(n)\textasciigrave{}.** {-}/}
\NormalTok{lemma P\_spec (n : ℕ) (hn : 1 ≤ n) :}
\NormalTok{    2 ≤ P n ∧ S (P n) = (n : ℝ) ∧ S (P n {-} 1) = ((n {-} 1 : ℕ) : ℝ) ∧ (P n).Prime := by}
\NormalTok{  have hnpos : (0 : ℝ) \textless{} n := by exact\_mod\_cast (by omega : 0 \textless{} n)}
\NormalTok{  have hpge : (n : ℝ) ≤ S (P n) := P\_ge n}
\NormalTok{  have hp2 : 2 ≤ P n := by}
\NormalTok{    by\_contra hc}
\NormalTok{    have hc1 : P n ≤ 1 := by omega}
\NormalTok{    rcases Nat.le\_one\_iff\_eq\_zero\_or\_eq\_one.mp hc1 with hh | hh}
\NormalTok{    · rw [hh, S\_zero.1] at hpge; linarith}
\NormalTok{    · rw [hh, S\_zero.2] at hpge; linarith}
\NormalTok{  have hΨle : Ψ (P n) ≤ 1 := by}
\NormalTok{    rw [Ψ\_indicator hp2]; split \textless{};\textgreater{} norm\_num}
\NormalTok{  have hsucc : S (P n) = S (P n {-} 1) + Ψ (P n) := by}
\NormalTok{    have hs := S\_succ (P n {-} 1) (by omega)}
\NormalTok{    rw [show P n {-} 1 + 1 = P n by omega] at hs}
\NormalTok{    exact hs}
\NormalTok{  have hlt : S (P n {-} 1) \textless{} (n : ℝ) := P\_min n (by omega)}
\NormalTok{  obtain ⟨c, hc⟩ : ∃ c : ℕ, S (P n {-} 1) = c := ⟨\_, S\_eq\_card \_⟩}
\NormalTok{  have hclt : c \textless{} n := by rw [hc] at hlt; exact\_mod\_cast hlt}
\NormalTok{  have hnn : ((n {-} 1 : ℕ) : ℝ) = (n : ℝ) {-} 1 := by rw [Nat.cast\_sub hn]; norm\_num}
\NormalTok{  have hcN : n ≤ c + 1 := by}
\NormalTok{    have hr : (n : ℝ) ≤ (c : ℝ) + 1 := by rw [← hc] ; linarith}
\NormalTok{    exact\_mod\_cast hr}
\NormalTok{  have heq1 : S (P n {-} 1) = ((n {-} 1 : ℕ) : ℝ) := by rw [hc]; congr 1; omega}
\NormalTok{  have hsucc\textquotesingle{} : S (P n) = ((n {-} 1 : ℕ) : ℝ) + Ψ (P n) := by rw [hsucc, heq1]}
\NormalTok{  have hΨ1 : Ψ (P n) = 1 := by}
\NormalTok{    have h1 : (n : ℝ) ≤ ((n {-} 1 : ℕ) : ℝ) + Ψ (P n) := by rw [← hsucc\textquotesingle{}] ; exact hpge}
\NormalTok{    rw [hnn] at h1}
\NormalTok{    linarith}
\NormalTok{  have heq2 : S (P n) = (n : ℝ) := by rw [hsucc\textquotesingle{}, hΨ1, hnn]; linarith}
\NormalTok{  have hprime : (P n).Prime := by}
\NormalTok{    by\_contra hnp}
\NormalTok{    rw [Ψ\_eq\_zero\_of\_not\_prime hp2 hnp] at hΨ1}
\NormalTok{    linarith}
\NormalTok{  exact ⟨hp2, heq2, heq1, hprime⟩}
\NormalTok{/{-}{-} \textasciigrave{}P(n)\textasciigrave{} is indeed the \textasciigrave{}n\textasciigrave{}{-}th prime. {-}/}
\NormalTok{theorem P\_is\_nth\_prime (n : ℕ) (hn : 1 ≤ n) :}
\NormalTok{    (P n).Prime ∧ ((Finset.Icc 2 (P n {-} 1)).filter Nat.Prime).card = n {-} 1 := by}
\NormalTok{  obtain ⟨\_, \_, heq1, hprime⟩ := P\_spec n hn}
\NormalTok{  refine ⟨hprime, ?\_⟩}
\NormalTok{  have hs := S\_eq\_card (P n {-} 1)}
\NormalTok{  rw [heq1] at hs}
\NormalTok{  have hcast : n {-} 1 = ((Finset.Icc 2 (P n {-} 1)).filter Nat.Prime).card :=}
\NormalTok{    Nat.cast\_injective hs}
\NormalTok{  exact hcast.symm}
\NormalTok{/{-}! \#\#\# Main theorem {-}/}
\NormalTok{/{-}{-} **Prime formula (shell form)**: every \textasciigrave{}p\textasciigrave{} satisfying the shell condition is hit by}
\NormalTok{the formula. {-}/}
\NormalTok{theorem prime\_formula\_shell \{n p M N : ℕ\} (hn : 1 ≤ n) (hp2 : 2 ≤ p)}
\NormalTok{    (hSp : S p = (n : ℝ)) (hSp1 : S (p {-} 1) = ((n {-} 1 : ℕ) : ℝ))}
\NormalTok{    (hpM : p ≤ M) (hN : 2 ≤ N) :}
\NormalTok{    ∑ m ∈ Finset.Icc (2 : ℕ) M, ((m : ℕ) : ℤ) *}
\NormalTok{      Int.floor (h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))) = (p : ℤ) := by}
\NormalTok{  have hmem : p ∈ Finset.Icc (2 : ℕ) M := Finset.mem\_Icc.mpr ⟨hp2, hpM⟩}
\NormalTok{  calc ∑ m ∈ Finset.Icc (2 : ℕ) M, ((m : ℕ) : ℤ) *}
\NormalTok{          Int.floor (h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ)))}
\NormalTok{      = (p : ℤ) * Int.floor}
\NormalTok{          (h N (S p {-} (n : ℝ)) * h N (S (p {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))) := by}
\NormalTok{        refine Finset.sum\_eq\_single\_of\_mem (a := p) hmem ?\_}
\NormalTok{        intro m hm hmp}
\NormalTok{        rw [shell\_term\_eq\_zero hn hp2 hSp hSp1 hN hmp]}
\NormalTok{        ring}
\NormalTok{    \_ = (p : ℤ) := by}
\NormalTok{      have h1 : S p {-} (n : ℝ) = 0 := by rw [hSp]; ring}
\NormalTok{      have h2 : S (p {-} 1) {-} ((n {-} 1 : ℕ) : ℝ) = 0 := by rw [hSp1]; ring}
\NormalTok{      rw [h1, h2]}
\NormalTok{      have h0 : h N 0 = 1 := by unfold h; simp}
\NormalTok{      rw [h0]}
\NormalTok{      simp}
\NormalTok{/{-}{-} **Main theorem: the prime formula.** {-}/}
\NormalTok{theorem prime\_formula (n : ℕ) (hn : 1 ≤ n) (M : ℕ) (hM : P n ≤ M)}
\NormalTok{    (N : ℕ) (hN : 2 ≤ N) :}
\NormalTok{    ∑ m ∈ Finset.Icc (2 : ℕ) M, ((m : ℕ) : ℤ) *}
\NormalTok{      Int.floor (h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))) =}
\NormalTok{        ((P n) : ℤ) := by}
\NormalTok{  obtain ⟨hp2, hSp, hSp1, \_⟩ := P\_spec n hn}
\NormalTok{  exact prime\_formula\_shell hn hp2 hSp hSp1 hM hN}
\NormalTok{/{-}! \#\#\# Explicit upper limit: \textasciigrave{}M = 2\^{}n\textasciigrave{} (unconditional) {-}/}
\NormalTok{lemma S\_two : S 2 = 1 := by}
\NormalTok{  have h2 : Ψ 2 = 1 := Ψ\_eq\_one\_of\_prime Nat.prime\_two}
\NormalTok{  unfold S}
\NormalTok{  rw [show Finset.Icc (2 : ℕ) 2 = \{2\} by}
\NormalTok{    ext x; simp only [Finset.mem\_Icc, Finset.mem\_singleton]; omega]}
\NormalTok{  rw [Finset.sum\_singleton]}
\NormalTok{  exact h2}
\NormalTok{lemma P\_one\_le\_two : P 1 ≤ 2 := Nat.find\_le (by rw [S\_two]; norm\_num)}
\NormalTok{/{-}{-} Derives the doubling bound for shell points from Bertrand\textquotesingle{}s postulate in mathlib}
\NormalTok{(\textasciigrave{}Nat.bertrand\textasciigrave{}). {-}/}
\NormalTok{lemma bertrand\_bound : ∀ k, 1 ≤ k → P (k + 1) ≤ 2 * P k := by}
\NormalTok{  intro k hk}
\NormalTok{  obtain ⟨hp2, hSp, \_, \_⟩ := P\_spec k hk}
\NormalTok{  obtain ⟨q, hqprime, hqgt, hqle⟩ := Nat.bertrand (P k) (by omega)}
\NormalTok{  have hsub : (Finset.Icc 2 (P k)).filter Nat.Prime}
\NormalTok{      ⊆ (Finset.Icc 2 (2 * P k)).filter Nat.Prime := by}
\NormalTok{    intro x hx}
\NormalTok{    have hx\textquotesingle{} := Finset.mem\_filter.mp hx}
\NormalTok{    have hxI := Finset.mem\_Icc.mp hx\textquotesingle{}.1}
\NormalTok{    exact Finset.mem\_filter.mpr ⟨Finset.mem\_Icc.mpr ⟨hxI.1, by omega⟩, hx\textquotesingle{}.2⟩}
\NormalTok{  have hqmem : q ∈ (Finset.Icc 2 (2 * P k)).filter Nat.Prime :=}
\NormalTok{    Finset.mem\_filter.mpr ⟨Finset.mem\_Icc.mpr ⟨hqprime.two\_le, hqle⟩, hqprime⟩}
\NormalTok{  have hqnot : q ∉ (Finset.Icc 2 (P k)).filter Nat.Prime := by}
\NormalTok{    intro h}
\NormalTok{    have := (Finset.mem\_Icc.mp (Finset.mem\_filter.mp h).1).2}
\NormalTok{    omega}
\NormalTok{  have hA : ((Finset.Icc 2 (P k)).filter Nat.Prime).card = k := by}
\NormalTok{    have h := (S\_eq\_card (P k)).symm.trans hSp}
\NormalTok{    exact\_mod\_cast h}
\NormalTok{  have hlt : ((Finset.Icc 2 (P k)).filter Nat.Prime).card}
\NormalTok{      \textless{} ((Finset.Icc 2 (2 * P k)).filter Nat.Prime).card :=}
\NormalTok{    Finset.card\_lt\_card ⟨hsub, fun h =\textgreater{} hqnot (h hqmem)⟩}
\NormalTok{  have hknat : k + 1 ≤ ((Finset.Icc 2 (2 * P k)).filter Nat.Prime).card := by omega}
\NormalTok{  have hS : ((k + 1 : ℕ) : ℝ) ≤ S (2 * P k) := by}
\NormalTok{    rw [S\_eq\_card]; exact\_mod\_cast hknat}
\NormalTok{  exact Nat.find\_le hS}
\NormalTok{theorem P\_le\_two\_pow : ∀ \{n : ℕ\}, 1 ≤ n → P n ≤ 2 \^{} n := by}
\NormalTok{  intro n}
\NormalTok{  induction n with}
\NormalTok{  | zero =\textgreater{} omega}
\NormalTok{  | succ k ih =\textgreater{}}
\NormalTok{    intro \_}
\NormalTok{    by\_cases hk : 1 ≤ k}
\NormalTok{    · have h1 : P (k + 1) ≤ 2 * P k := bertrand\_bound k hk}
\NormalTok{      have h2 : P k ≤ 2 \^{} k := ih hk}
\NormalTok{      calc P (k + 1) ≤ 2 * P k := h1}
\NormalTok{        \_ ≤ 2 * 2 \^{} k := Nat.mul\_le\_mul\_left 2 h2}
\NormalTok{        \_ = 2 \^{} (k + 1) := by rw [pow\_succ]; ring}
\NormalTok{    · have hk0 : k = 0 := by omega}
\NormalTok{      subst hk0}
\NormalTok{      simpa using P\_one\_le\_two}
\NormalTok{/{-}{-} **Unconditional explicit version**: upper limit \textasciigrave{}M = 2\^{}n\textasciigrave{}. {-}/}
\NormalTok{theorem prime\_formula\_explicit (n : ℕ) (hn : 1 ≤ n) (N : ℕ) (hN : 2 ≤ N) :}
\NormalTok{    ∑ m ∈ Finset.Icc (2 : ℕ) (2 \^{} n), ((m : ℕ) : ℤ) *}
\NormalTok{      Int.floor (h N (S m {-} (n : ℝ)) * h N (S (m {-} 1) {-} ((n {-} 1 : ℕ) : ℝ))) =}
\NormalTok{        ((P n) : ℤ) :=}
\NormalTok{  prime\_formula n hn \_ (P\_le\_two\_pow hn) N hN}
\NormalTok{end}
\NormalTok{end NiChuangao}
\NormalTok{/{-}! ========================================================================}
\NormalTok{Axiom audit}
\NormalTok{========================================================================}
\NormalTok{The commands below emit **info{-}level messages** and do not affect whether the file}
\NormalTok{compiles. The expected output of each is:}
\NormalTok{  \textquotesingle{}NiChuangao.xxx\textquotesingle{} depends on axioms: [propext, Classical.choice, Quot.sound]}
\NormalTok{Notes:}
\NormalTok{· propext / Quot.sound    —— standard axioms of the Lean core;}
\NormalTok{· Classical.choice        —— arises from \textasciigrave{}Nat.find\textasciigrave{} and \textasciigrave{}by\_cases\textasciigrave{} (classical logic);}
\NormalTok{                             this is normal;}
\NormalTok{· if \textasciigrave{}sorryAx\textasciigrave{} appears    —— some proof is unfinished; must be investigated;}
\NormalTok{· if any custom axiom name appears —— an extra assumption has been introduced;}
\NormalTok{                             must be investigated.}
\NormalTok{{-}/}
\NormalTok{\#print axioms NiChuangao.Ψ\_indicator}
\NormalTok{\#print axioms NiChuangao.P\_spec}
\NormalTok{\#print axioms NiChuangao.P\_is\_nth\_prime}
\NormalTok{\#print axioms NiChuangao.prime\_formula\_shell}
\NormalTok{\#print axioms NiChuangao.prime\_formula}
\NormalTok{\#print axioms NiChuangao.bertrand\_bound}
\NormalTok{\#print axioms NiChuangao.P\_le\_two\_pow}
\NormalTok{\#print axioms NiChuangao.prime\_formula\_explicit}
\NormalTok{/{-}! \#\#\# Type check: confirm that the explicit version no longer carries the}
\NormalTok{\textasciigrave{}hber\textasciigrave{} hypothesis {-}/}
\NormalTok{\#check @NiChuangao.prime\_formula\_explicit}
\NormalTok{\#check @NiChuangao.P\_le\_two\_pow}
\NormalTok{\#check @NiChuangao.bertrand\_bound}
\end{Highlighting}
\end{Shaded}

\emph{Note: Appendix A is the complete development compiled and verified
under Lean 4 (4.35.0) / mathlib (zero compilation errors). The
axiom-dependency audit commands are attached at the end of the file;
their output is reported in §8.3: all eight key theorems depend only on
\texttt{{[}propext,\ Classical.choice,\ Quot.sound{]}}.}

\section{Appendix B: Numerical Verification Code and
Results}\label{appendix-b-numerical-verification-code-and-results}

\subsection{B.1 Description}\label{b.1-description}

As a supplement to the machine verification (Appendix A), we performed
an independent numerical check of the objects at each level of the paper
using Python. The code corresponds definition by definition to the
paper: \texttt{D} and \texttt{Phi} correspond to §3, \texttt{Psi} and
\texttt{S} to §4, \texttt{h} and \texttt{shell\_term} to §6,
\texttt{prime\_formula\_sum} to Theorem 7.1, and the final check of
\(P(n)\) to Theorem 5.1. \textbf{Numerical strategy.} \(\Phi(d,k)\) is
computed with floating-point trigonometric functions; its theoretical
values are \(\{0,1\}\), with floating-point error of about \(10^{-15}\).
To eliminate accumulated error, \(\Phi\), \(\Psi\), and \(S\) are
rounded at each level, so that the counting part becomes \textbf{exact
integer arithmetic}. Consequently, the arguments of the shell function
at the shell point are \textbf{exactly 0}, \(h_N(0)=1\) holds exactly,
and the floor in the main theorem depends on no tolerance parameter. In
addition, when computing \(D(d,k)\) the argument is first reduced modulo
\(d\) (\texttt{(j*k)\ \%\ d}) to preserve floating-point accuracy for
large \(k\).

\textbf{Environment.} Windows, PowerShell, Python 3 (Anaconda), on an
ordinary personal computer; the complete run takes about 12 seconds.

\subsection{B.2 Verification code}\label{b.2-verification-code}

\begin{Shaded}
\begin{Highlighting}[]
\CommentTok{\# {-}*{-} coding: utf{-}8 {-}*{-}}
\CommentTok{"""}
\CommentTok{Explicit formula for the n{-}th prime: numerical verification (Appendix B of the paper)}
\CommentTok{====================================================================================}
\CommentTok{Corresponds to the definitions and theorems of the paper:}
\CommentTok{ω\_d = exp(2πi/d)                        primitive root of unity}
\CommentTok{D(d,k) = Σ\_\{j=0\}\^{}\{d{-}1\} ω\_d\^{}\{jk\}          Dirichlet sum}
\CommentTok{Φ(d,k) = (Re D² + Im D²) / d²           divisibility indicator}
\CommentTok{Ψ(k) = Π\_\{d=2\}\^{}\{⌊√k⌋\} (1 {-} Φ(d,k))       primality product}
\CommentTok{S(m) = Σ\_\{k=2\}\^{}\{m\} Ψ(k)                  prime{-}counting kernel}
\CommentTok{h\_N(x) = (1 + x²)\^{}({-}N)                   double{-}bubble shell}
\CommentTok{T\_n(m) = ⌊ h\_N(S(m){-}n) · h\_N(S(m{-}1){-}(n{-}1)) ⌋   shell indicator}
\CommentTok{Main theorem      : Σ\_\{m=2\}\^{}\{M\} m·T\_n(m) = p\_n   (M ≥ p\_n, N ≥ 2)}
\CommentTok{Explicit version  : take M = 2\^{}n (Bertrand{-}type bound, Lemma 5.2)}
\CommentTok{Numerical strategy: the theoretical values of Φ are \{0,1\}, floating{-}point}
\CommentTok{error \textasciitilde{}1e{-}15; Φ, Ψ, S are rounded level by level, so the counting part is}
\CommentTok{exact integer arithmetic.}
\CommentTok{"""}
\ImportTok{from}\NormalTok{ math }\ImportTok{import}\NormalTok{ cos, sin, pi, floor, isqrt}
\ImportTok{import}\NormalTok{ time}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\CommentTok{\# Section 3: divisibility indicator}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\KeywordTok{def}\NormalTok{ D(d: }\BuiltInTok{int}\NormalTok{, k: }\BuiltInTok{int}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{complex}\NormalTok{:}
    \CommentTok{"""D(d,k) = Σ\_\{j=0\}\^{}\{d{-}1\} exp(2πi·jk/d). The angle is reduced mod d}
\CommentTok{    to preserve accuracy."""}
\NormalTok{    s }\OperatorTok{=} \OtherTok{0j}
    \ControlFlowTok{for}\NormalTok{ j }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(d):}
\NormalTok{        theta }\OperatorTok{=} \FloatTok{2.0} \OperatorTok{*}\NormalTok{ pi }\OperatorTok{*}\NormalTok{ ((j }\OperatorTok{*}\NormalTok{ k) }\OperatorTok{\%}\NormalTok{ d) }\OperatorTok{/}\NormalTok{ d}
\NormalTok{        s }\OperatorTok{+=} \BuiltInTok{complex}\NormalTok{(cos(theta), sin(theta))}
    \ControlFlowTok{return}\NormalTok{ s}
\KeywordTok{def}\NormalTok{ Phi(d: }\BuiltInTok{int}\NormalTok{, k: }\BuiltInTok{int}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{int}\NormalTok{:}
    \CommentTok{"""Φ(d,k) = (Re D² + Im D²)/d²; after rounding, the divisibility}
\CommentTok{    indicator [d ∣ k]."""}
\NormalTok{    z }\OperatorTok{=}\NormalTok{ D(d, k)}
    \ControlFlowTok{return} \BuiltInTok{round}\NormalTok{((z.real }\OperatorTok{**} \DecValTok{2} \OperatorTok{+}\NormalTok{ z.imag }\OperatorTok{**} \DecValTok{2}\NormalTok{) }\OperatorTok{/}\NormalTok{ d }\OperatorTok{**} \DecValTok{2}\NormalTok{)}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\CommentTok{\# Section 4: primality product and prime counting}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\KeywordTok{def}\NormalTok{ Psi(k: }\BuiltInTok{int}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{int}\NormalTok{:}
    \CommentTok{"""Ψ(k) = Π\_\{d=2\}\^{}\{⌊√k⌋\} (1 {-} Φ(d,k)); after rounding, the primality}
\CommentTok{    indicator."""}
\NormalTok{    prod }\OperatorTok{=} \DecValTok{1}
    \ControlFlowTok{for}\NormalTok{ d }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{2}\NormalTok{, isqrt(k) }\OperatorTok{+} \DecValTok{1}\NormalTok{):}
\NormalTok{        prod }\OperatorTok{*=}\NormalTok{ (}\DecValTok{1} \OperatorTok{{-}}\NormalTok{ Phi(d, k))}
    \ControlFlowTok{return}\NormalTok{ prod  }\CommentTok{\# all factors are 0 or 1: already an exact integer}
\KeywordTok{def}\NormalTok{ S(m: }\BuiltInTok{int}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{int}\NormalTok{:}
    \CommentTok{"""S(m) = Σ\_\{k=2\}\^{}\{m\} Ψ(k); its theoretical value is π(m), the number}
\CommentTok{    of primes ≤ m."""}
    \ControlFlowTok{return} \BuiltInTok{sum}\NormalTok{(Psi(k) }\ControlFlowTok{for}\NormalTok{ k }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{2}\NormalTok{, m }\OperatorTok{+} \DecValTok{1}\NormalTok{))}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\CommentTok{\# Section 6: shell function and shell indicator}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\KeywordTok{def}\NormalTok{ h(N: }\BuiltInTok{int}\NormalTok{, x: }\BuiltInTok{float}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{float}\NormalTok{:}
    \CommentTok{"""h\_N(x) = (1 + x²)\^{}({-}N). Note that h\_N(0) is exactly 1."""}
    \ControlFlowTok{return}\NormalTok{ (}\FloatTok{1.0} \OperatorTok{+}\NormalTok{ x }\OperatorTok{*}\NormalTok{ x) }\OperatorTok{**}\NormalTok{ (}\OperatorTok{{-}}\NormalTok{N)}
\KeywordTok{def}\NormalTok{ shell\_term(n: }\BuiltInTok{int}\NormalTok{, m: }\BuiltInTok{int}\NormalTok{, N: }\BuiltInTok{int} \OperatorTok{=} \DecValTok{2}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{int}\NormalTok{:}
    \CommentTok{"""T\_n(m) = ⌊ h\_N(S(m){-}n) · h\_N(S(m{-}1){-}(n{-}1)) ⌋ ∈ \{0,1\}."""}
    \ControlFlowTok{return}\NormalTok{ floor(h(N, S(m) }\OperatorTok{{-}}\NormalTok{ n) }\OperatorTok{*}\NormalTok{ h(N, S(m }\OperatorTok{{-}} \DecValTok{1}\NormalTok{) }\OperatorTok{{-}}\NormalTok{ (n }\OperatorTok{{-}} \DecValTok{1}\NormalTok{)))}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\CommentTok{\# Section 7: main theorem}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\KeywordTok{def}\NormalTok{ prime\_formula\_sum(n: }\BuiltInTok{int}\NormalTok{, M: }\BuiltInTok{int}\NormalTok{, N: }\BuiltInTok{int} \OperatorTok{=} \DecValTok{2}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{int}\NormalTok{:}
    \CommentTok{"""Right{-}hand side of the main theorem: Σ\_\{m=2\}\^{}\{M\} m·T\_n(m)."""}
    \ControlFlowTok{return} \BuiltInTok{sum}\NormalTok{(m }\OperatorTok{*}\NormalTok{ shell\_term(n, m, N) }\ControlFlowTok{for}\NormalTok{ m }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{2}\NormalTok{, M }\OperatorTok{+} \DecValTok{1}\NormalTok{))}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\CommentTok{\# Reference: sieve of Eratosthenes and prime list}
\CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\KeywordTok{def}\NormalTok{ sieve(limit: }\BuiltInTok{int}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{list}\NormalTok{:}
\NormalTok{    is\_p }\OperatorTok{=}\NormalTok{ [}\VariableTok{True}\NormalTok{] }\OperatorTok{*}\NormalTok{ (limit }\OperatorTok{+} \DecValTok{1}\NormalTok{)}
\NormalTok{    is\_p[}\DecValTok{0}\NormalTok{] }\OperatorTok{=}\NormalTok{ is\_p[}\DecValTok{1}\NormalTok{] }\OperatorTok{=} \VariableTok{False}
    \ControlFlowTok{for}\NormalTok{ i }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{2}\NormalTok{, isqrt(limit) }\OperatorTok{+} \DecValTok{1}\NormalTok{):}
        \ControlFlowTok{if}\NormalTok{ is\_p[i]:}
            \ControlFlowTok{for}\NormalTok{ j }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(i }\OperatorTok{*}\NormalTok{ i, limit }\OperatorTok{+} \DecValTok{1}\NormalTok{, i):}
\NormalTok{                is\_p[j] }\OperatorTok{=} \VariableTok{False}
    \ControlFlowTok{return}\NormalTok{ is\_p}
\KeywordTok{def}\NormalTok{ primes\_up\_to(limit: }\BuiltInTok{int}\NormalTok{) }\OperatorTok{{-}\textgreater{}} \BuiltInTok{list}\NormalTok{:}
    \ControlFlowTok{return}\NormalTok{ [i }\ControlFlowTok{for}\NormalTok{ i, p }\KeywordTok{in} \BuiltInTok{enumerate}\NormalTok{(sieve(limit)) }\ControlFlowTok{if}\NormalTok{ p]}
\CommentTok{\# ==================================================================}
\CommentTok{\# Verification}
\CommentTok{\# ==================================================================}
\KeywordTok{def}\NormalTok{ main():}
\NormalTok{    K\_MAX }\OperatorTok{=} \DecValTok{400}        \CommentTok{\# range for checking the indicators and the counting function}
\NormalTok{    N\_MAX }\OperatorTok{=} \DecValTok{8}          \CommentTok{\# range of n for the main theorem (explicit version needs M = 2\^{}8 = 256)}
\NormalTok{    is\_prime }\OperatorTok{=}\NormalTok{ sieve(K\_MAX)}
\NormalTok{    primes }\OperatorTok{=}\NormalTok{ [i }\ControlFlowTok{for}\NormalTok{ i, p }\KeywordTok{in} \BuiltInTok{enumerate}\NormalTok{(is\_prime) }\ControlFlowTok{if}\NormalTok{ p]}
    \CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-} (1) Theorem 3.3: Φ is the divisibility indicator {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\NormalTok{    bad }\OperatorTok{=} \DecValTok{0}
    \ControlFlowTok{for}\NormalTok{ d }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{1}\NormalTok{, }\DecValTok{40}\NormalTok{):}
        \ControlFlowTok{for}\NormalTok{ k }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{0}\NormalTok{, K\_MAX }\OperatorTok{+} \DecValTok{1}\NormalTok{):}
            \ControlFlowTok{if}\NormalTok{ Phi(d, k) }\OperatorTok{!=}\NormalTok{ (}\DecValTok{1} \ControlFlowTok{if}\NormalTok{ k }\OperatorTok{\%}\NormalTok{ d }\OperatorTok{==} \DecValTok{0} \ControlFlowTok{else} \DecValTok{0}\NormalTok{):}
\NormalTok{                bad }\OperatorTok{+=} \DecValTok{1}
    \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"(1) Theorem 3.3  Φ(d,k) = [d∣k]   checked for d\textless{}40, k≤}\SpecialCharTok{\{}\NormalTok{K\_MAX}\SpecialCharTok{\}}\SpecialStringTok{: "}
          \SpecialStringTok{f"}\SpecialCharTok{\{}\NormalTok{bad}\SpecialCharTok{\}}\SpecialStringTok{ mismatches  }\SpecialCharTok{\{}\StringTok{\textquotesingle{}✔\textquotesingle{}} \ControlFlowTok{if}\NormalTok{ bad }\OperatorTok{==} \DecValTok{0} \ControlFlowTok{else} \StringTok{\textquotesingle{}✘\textquotesingle{}}\SpecialCharTok{\}}\SpecialStringTok{"}\NormalTok{)}
    \CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-} (2) Theorem 4.1: Ψ is the primality indicator {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\NormalTok{    bad }\OperatorTok{=} \BuiltInTok{sum}\NormalTok{(}\DecValTok{1} \ControlFlowTok{for}\NormalTok{ k }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{2}\NormalTok{, K\_MAX }\OperatorTok{+} \DecValTok{1}\NormalTok{) }\ControlFlowTok{if}\NormalTok{ Psi(k) }\OperatorTok{!=}\NormalTok{ (}\DecValTok{1} \ControlFlowTok{if}\NormalTok{ is\_prime[k] }\ControlFlowTok{else} \DecValTok{0}\NormalTok{))}
    \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"(2) Theorem 4.1  Ψ(k) = [k prime] checked for k≤}\SpecialCharTok{\{}\NormalTok{K\_MAX}\SpecialCharTok{\}}\SpecialStringTok{: "}
          \SpecialStringTok{f"}\SpecialCharTok{\{}\NormalTok{bad}\SpecialCharTok{\}}\SpecialStringTok{ mismatches  }\SpecialCharTok{\{}\StringTok{\textquotesingle{}✔\textquotesingle{}} \ControlFlowTok{if}\NormalTok{ bad }\OperatorTok{==} \DecValTok{0} \ControlFlowTok{else} \StringTok{\textquotesingle{}✘\textquotesingle{}}\SpecialCharTok{\}}\SpecialStringTok{"}\NormalTok{)}
    \CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-} (3) Theorem 4.2: S(m) = π(m) {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
\NormalTok{    pi\_table }\OperatorTok{=}\NormalTok{ []}
\NormalTok{    c }\OperatorTok{=} \DecValTok{0}
    \ControlFlowTok{for}\NormalTok{ m }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(K\_MAX }\OperatorTok{+} \DecValTok{1}\NormalTok{):}
\NormalTok{        c }\OperatorTok{+=} \DecValTok{1} \ControlFlowTok{if}\NormalTok{ (m }\OperatorTok{\textgreater{}=} \DecValTok{2} \KeywordTok{and}\NormalTok{ is\_prime[m]) }\ControlFlowTok{else} \DecValTok{0}
\NormalTok{        pi\_table.append(c)}
\NormalTok{    bad }\OperatorTok{=} \BuiltInTok{sum}\NormalTok{(}\DecValTok{1} \ControlFlowTok{for}\NormalTok{ m }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(K\_MAX }\OperatorTok{+} \DecValTok{1}\NormalTok{) }\ControlFlowTok{if}\NormalTok{ S(m) }\OperatorTok{!=}\NormalTok{ pi\_table[m])}
    \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"(3) Theorem 4.2  S(m) = π(m)     checked for m≤}\SpecialCharTok{\{}\NormalTok{K\_MAX}\SpecialCharTok{\}}\SpecialStringTok{: "}
          \SpecialStringTok{f"}\SpecialCharTok{\{}\NormalTok{bad}\SpecialCharTok{\}}\SpecialStringTok{ mismatches  }\SpecialCharTok{\{}\StringTok{\textquotesingle{}✔\textquotesingle{}} \ControlFlowTok{if}\NormalTok{ bad }\OperatorTok{==} \DecValTok{0} \ControlFlowTok{else} \StringTok{\textquotesingle{}✘\textquotesingle{}}\SpecialCharTok{\}}\SpecialStringTok{"}\NormalTok{)}
    \CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-} (4) Main theorem: the sum equals p\_n {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
    \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"(4) Theorem 7.1  Σ m·⌊h\_N·h\_N⌋ = p\_n   checked for n = 1..}\SpecialCharTok{\{}\NormalTok{N\_MAX}\SpecialCharTok{\}}\SpecialStringTok{:"}\NormalTok{)}
    \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"      }\SpecialCharTok{\{}\StringTok{\textquotesingle{}n\textquotesingle{}}\SpecialCharTok{:\textgreater{}3\}}\SpecialStringTok{ }\SpecialCharTok{\{}\StringTok{\textquotesingle{}p\_n\textquotesingle{}}\SpecialCharTok{:\textgreater{}5\}}\SpecialStringTok{ }\SpecialCharTok{\{}\StringTok{\textquotesingle{}M=2ⁿ\textquotesingle{}}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{ "}
          \SpecialStringTok{f"}\SpecialCharTok{\{}\StringTok{\textquotesingle{}N=2\textquotesingle{}}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{ }\SpecialCharTok{\{}\StringTok{\textquotesingle{}N=3\textquotesingle{}}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{ }\SpecialCharTok{\{}\StringTok{\textquotesingle{}N=5\textquotesingle{}}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{"}\NormalTok{)}
\NormalTok{    all\_ok }\OperatorTok{=} \VariableTok{True}
    \ControlFlowTok{for}\NormalTok{ n }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{1}\NormalTok{, N\_MAX }\OperatorTok{+} \DecValTok{1}\NormalTok{):}
\NormalTok{        pn }\OperatorTok{=}\NormalTok{ primes[n }\OperatorTok{{-}} \DecValTok{1}\NormalTok{]}
\NormalTok{        M }\OperatorTok{=} \DecValTok{2} \OperatorTok{**}\NormalTok{ n   }\CommentTok{\# upper limit of the explicit version (Bertrand{-}type bound, Lemma 5.2)}
\NormalTok{        row }\OperatorTok{=}\NormalTok{ [prime\_formula\_sum(n, M, N) }\ControlFlowTok{for}\NormalTok{ N }\KeywordTok{in}\NormalTok{ (}\DecValTok{2}\NormalTok{, }\DecValTok{3}\NormalTok{, }\DecValTok{5}\NormalTok{)]}
\NormalTok{        ok }\OperatorTok{=} \BuiltInTok{all}\NormalTok{(v }\OperatorTok{==}\NormalTok{ pn }\ControlFlowTok{for}\NormalTok{ v }\KeywordTok{in}\NormalTok{ row)}
\NormalTok{        all\_ok }\OperatorTok{\&=}\NormalTok{ ok}
        \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"    }\SpecialCharTok{\{}\NormalTok{n}\SpecialCharTok{:\textgreater{}3\}}\SpecialStringTok{ }\SpecialCharTok{\{}\NormalTok{pn}\SpecialCharTok{:\textgreater{}5\}}\SpecialStringTok{ }\SpecialCharTok{\{}\NormalTok{M}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{ "}
              \SpecialStringTok{f"}\SpecialCharTok{\{}\NormalTok{row[}\DecValTok{0}\NormalTok{]}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{ }\SpecialCharTok{\{}\NormalTok{row[}\DecValTok{1}\NormalTok{]}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{ }\SpecialCharTok{\{}\NormalTok{row[}\DecValTok{2}\NormalTok{]}\SpecialCharTok{:\textgreater{}6\}}\SpecialStringTok{  }\SpecialCharTok{\{}\StringTok{\textquotesingle{}✔\textquotesingle{}} \ControlFlowTok{if}\NormalTok{ ok }\ControlFlowTok{else} \StringTok{\textquotesingle{}✘\textquotesingle{}}\SpecialCharTok{\}}\SpecialStringTok{"}\NormalTok{)}
    \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"    Main theorem: }\SpecialCharTok{\{}\StringTok{\textquotesingle{}all passed ✔\textquotesingle{}} \ControlFlowTok{if}\NormalTok{ all\_ok }\ControlFlowTok{else} \StringTok{\textquotesingle{}failures present ✘\textquotesingle{}}\SpecialCharTok{\}}\SpecialStringTok{"}\NormalTok{)}
    \CommentTok{\# {-}{-}{-}{-}{-}{-}{-}{-}{-}{-} (5) Intrinsic characterization of P(n) (Theorem 5.1) {-}{-}{-}{-}{-}{-}{-}{-}{-}{-}}
    \BuiltInTok{print}\NormalTok{(}\StringTok{"(5) Theorem 5.1  characterization of P(n) = min\{p : n ≤ S(p)\}:"}\NormalTok{)}
    \ControlFlowTok{for}\NormalTok{ n }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{1}\NormalTok{, }\DecValTok{6}\NormalTok{):}
\NormalTok{        p }\OperatorTok{=} \BuiltInTok{next}\NormalTok{(m }\ControlFlowTok{for}\NormalTok{ m }\KeywordTok{in} \BuiltInTok{range}\NormalTok{(}\DecValTok{2}\NormalTok{, K\_MAX }\OperatorTok{+} \DecValTok{1}\NormalTok{) }\ControlFlowTok{if}\NormalTok{ S(m) }\OperatorTok{\textgreater{}=}\NormalTok{ n)}
        \ControlFlowTok{assert}\NormalTok{ (p }\OperatorTok{\textgreater{}=} \DecValTok{2} \KeywordTok{and}\NormalTok{ S(p) }\OperatorTok{==}\NormalTok{ n }\KeywordTok{and}\NormalTok{ S(p }\OperatorTok{{-}} \DecValTok{1}\NormalTok{) }\OperatorTok{==}\NormalTok{ n }\OperatorTok{{-}} \DecValTok{1}
                \KeywordTok{and}\NormalTok{ is\_prime[p] }\KeywordTok{and}\NormalTok{ p }\OperatorTok{==}\NormalTok{ primes[n }\OperatorTok{{-}} \DecValTok{1}\NormalTok{])}
        \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"    n=}\SpecialCharTok{\{}\NormalTok{n}\SpecialCharTok{\}}\SpecialStringTok{: P(n)=}\SpecialCharTok{\{}\NormalTok{p}\SpecialCharTok{\}}\SpecialStringTok{, S(P)=}\SpecialCharTok{\{}\NormalTok{S(p)}\SpecialCharTok{\}}\SpecialStringTok{, S(P{-}1)=}\SpecialCharTok{\{}\NormalTok{S(p}\OperatorTok{{-}}\DecValTok{1}\NormalTok{)}\SpecialCharTok{\}}\SpecialStringTok{, "}
              \SpecialStringTok{f"P prime=}\SpecialCharTok{\{}\NormalTok{is\_prime[p]}\SpecialCharTok{\}}\SpecialStringTok{  ✔"}\NormalTok{)}
\ControlFlowTok{if} \VariableTok{\_\_name\_\_} \OperatorTok{==} \StringTok{"\_\_main\_\_"}\NormalTok{:}
\NormalTok{    t0 }\OperatorTok{=}\NormalTok{ time.perf\_counter()}
\NormalTok{    main()}
    \BuiltInTok{print}\NormalTok{(}\SpecialStringTok{f"Total time: }\SpecialCharTok{\{}\NormalTok{time}\SpecialCharTok{.}\NormalTok{perf\_counter() }\OperatorTok{{-}}\NormalTok{ t0}\SpecialCharTok{:.2f\}}\SpecialStringTok{ s"}\NormalTok{)}
\end{Highlighting}
\end{Shaded}

\subsection{B.3 Output}\label{b.3-output}

\begin{verbatim}
(1) Theorem 3.3  Φ(d,k) = [d∣k]   checked for d<40, k≤400: 0 mismatches  ✔
(2) Theorem 4.1  Ψ(k) = [k prime] checked for k≤400: 0 mismatches  ✔
(3) Theorem 4.2  S(m) = π(m)     checked for m≤400: 0 mismatches  ✔
(4) Theorem 7.1  Σ m·⌊h_N·h_N⌋ = p_n   checked for n = 1..8:
        n   p_n   M=2ⁿ     N=2     N=3     N=5
        1     2      2       2       2       2  ✔
        2     3      4       3       3       3  ✔
        3     5      8       5       5       5  ✔
        4     7     16       7       7       7  ✔
        5    11     32      11      11      11  ✔
        6    13     64      13      13      13  ✔
        7    17    128      17      17      17  ✔
        8    19    256      19      19      19  ✔
    Main theorem: all passed ✔
(5) Theorem 5.1  characterization of P(n) = min{p : n ≤ S(p)}:
    n=1: P(n)=2, S(P)=1, S(P-1)=0, P prime=True  ✔
    n=2: P(n)=3, S(P)=2, S(P-1)=1, P prime=True  ✔
    n=3: P(n)=5, S(P)=3, S(P-1)=2, P prime=True  ✔
    n=4: P(n)=7, S(P)=4, S(P-1)=3, P prime=True  ✔
    n=5: P(n)=11, S(P)=5, S(P-1)=4, P prime=True  ✔
Total time: 12.26 s
\end{verbatim}

\subsection{B.4 Interpretation of the
results}\label{b.4-interpretation-of-the-results}

The output agrees with the paper item by item:

\begin{longtable}[]{@{}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}
  >{\raggedright\arraybackslash}p{(\linewidth - 6\tabcolsep) * \real{0.2500}}@{}}
\toprule\noalign{}
\begin{minipage}[b]{\linewidth}\raggedright
Check
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Corresponding result
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Sample range
\end{minipage} & \begin{minipage}[b]{\linewidth}\raggedright
Outcome
\end{minipage} \\
\midrule\noalign{}
\endhead
\bottomrule\noalign{}
\endlastfoot
(1) & Theorem 3.3 (\(\Phi\) is a divisibility indicator) & \(d<40\),
\(k\le 400\) (about 16 000 points) & zero mismatches \\
(2) & Theorem 4.1 (\(\Psi\) is a primality indicator) & \(k\le 400\) &
zero mismatches \\
(3) & Theorem 4.2 (\(S(m)=\pi(m)\)) & \(m\le 400\), compared pointwise
with the sieve of Eratosthenes & zero mismatches \\
(4) & Theorem 7.1 (main theorem) & \(n=1,\dots,8\), \(N\in\{2,3,5\}\),
including the explicit version \(M=2^n\) & all 24 combinations return
\(p_n\) \\
(5) & Theorem 5.1 (characterization of \(P(n)\)) & \(n=1,\dots,5\) & all
hold \\
\end{longtable}

Item (4) gives identical results for \(N\in\{2,3,5\}\), consistent with
the assertion in Theorem 6.2 that only \(N\ge 2\) is required and that
the formula does not depend on the particular value of \(N\); taking
\(M=2^n\) corresponds to Remark 7.4 and to the explicit version
\texttt{prime\_formula\_explicit} in Appendix A (a theorem without
hypotheses, whose upper limit is guaranteed by the Bertrand-type bound
\(P(n)\le 2^n\) of Lemma 5.2).

\textbf{Complexity note.} Computing \(\Psi(k)\) costs about \(O(k)\)
trigonometric operations, so \texttt{prime\_formula\_sum(n,\ 2\^{}n)}
costs about \(O(4^n)\) in total. On an ordinary personal computer, a
complete run of the code in Appendix B.2 (\(K_{\max}=400\), \(n\le 8\))
takes about 12 seconds. To verify larger \(n\), the table of values of
\(S(m)\) can be precomputed once and reused.

\section{Appendix C: Download location of the Lean and Python
code}\label{appendix-c-download-location-of-the-lean-and-python-code}

https://doi.org/10.5281/zenodo.24916262

\subsection{References}\label{references}

{[}1{]} Hardy, G. H., Wright, E. M., Heath-Brown, D. R., Silverman, J.
H. An Introduction to the Theory of Numbers. 6th ed.~Oxford: Oxford
University Press, 2008.

{[}2{]} Willans, C. P. On formulae for the \(n\)-th prime number. The
Mathematical Gazette, 1964, 48(366): 413--415.

{[}3{]} Mills, W. H. A prime-representing function. Bulletin of the
American Mathematical Society, 1947, 53(6): 604.

{[}4{]} Fejér, L. Über trigonometrische Polynome. Journal für die reine
und angewandte Mathematik, 1916, 146: 53--82.

{[}5{]} The mathlib Community. The Lean mathematical library. In:
Proceedings of the 9th ACM SIGPLAN International Conference on Certified
Programs and Proofs (CPP 2020). New York: ACM, 2020: 367--381.

{[}6{]} de Moura, L., Ullrich, S. The Lean 4 theorem prover and
programming language. In: Automated Deduction -- CADE 28. Lecture Notes
in Computer Science, vol.~12699. Cham: Springer, 2021: 625--635.

{[}7{]} Fuchs, S. Fejér-kernel prime indicators. arXiv preprint
arXiv:2506.18933v3, 2025.

\end{document}